\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,tikz,tikz-cd,booktabs}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\definecolor{sea}{RGB}{0,94,104}
\definecolor{rust}{RGB}{158,62,22}
\definecolor{ink}{RGB}{37,52,74}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{orcidlink,needspace}
\hypersetup{pdftitle={Lattice width and the length of Cayley decompositions in terms of Ehrhart degree},pdfauthor={Pedro M. M. de Castro}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\ee}{e}
\DeclareMathOperator{\latwidth}{width}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\htg}{ht}
\DeclareMathOperator{\supp}{supp}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\tikzset{edge/.style={draw=ink,line width=.75pt},hiddenedge/.style={draw=ink!80,dash pattern=on 2.4pt off 1.7pt,line width=.66pt},proj/.style={draw=ink,line width=.7pt,-{Stealth[length=2mm,width=1.4mm]}},point/.style={fill=ink,circle,inner sep=1.94pt},fiber/.style={draw=sea,line width=1.5pt}}
\newcommand{\figref}[1]{Fig.~\ref{fig:#1}}
\newcommand{\tabref}[1]{Table~\ref{tab:#1}}
\title{Lattice width and the length of Cayley decompositions\\ in terms of Ehrhart degree}
\author{Pedro M. M. de Castro\,\orcidlink{0000-0002-9470-7458}\\
\small Centro de Inform\'atica, Universidade Federal de Pernambuco\\
\small Recife, Pernambuco, Brazil\\
\small \texttt{pmmc@cin.ufpe.br}}
\date{December 15, 2026}
\begin{document}
\maketitle
\begin{abstract}
How many factors in a Cayley decomposition of a full-dimensional lattice polytope \(P\subset\R^d\) can one guarantee from its dimension \(d\ge1\) and Ehrhart degree \(s\)? We prove that \(P\) has lattice width one for \(d>2s\) and at most two for \(d=2s\). For each \(s\ge1\), the threshold for two factors is therefore \(2s+1\). Write \(C(P)\) for the largest number of factors. At fixed degree \(s\), the maximum of \(d+1-C(P)\) over all dimensions is \(4s-s^{2/3+o(1)}\) as \(s\to\infty\), even among empty simplices. Let \(\Gamma_P\) be generated by differences of lattice points in \(P\). We prove the sharp bound \(d+1-C(P)\le2s\) for a class of quotients \(\Z^d/\Gamma_P\) including cyclic groups and abelian groups of prime power order generated by at most two elements. We reduce the extremal problem to simplices by eliminating affine relations. A change of measure then gives disjoint zero sums among characters of order two. We also show that every positive-dimensional lattice simplex with vanishing local \(h^*\)-polynomial has width at most two. All eleven numbered results have been \hyperlink{formalization.2}{formalized in Lean~4}.
\end{abstract}
\medskip
{\small
\noindent\textbf{AI-use disclosure.}
The author used OpenAI's ChatGPT and Codex as tools for literature retrieval, mathematical exploration, proof development, formalization in Lean~4 and manuscript preparation, along with Antigravity for exposition and Claude for critical review and mathematical suggestions. The author refined the manuscript through multiple iterations of critical review, verification and revision before reaching the final version. Responsibility for the mathematical statements and the final manuscript rests entirely with the author.\par}
\medskip


\section{Introduction}
How much of the geometry of a polytope can we recover by counting lattice points in its dilates? Consider the pyramid with base \([0,1]^2\times\{0\}\) and apex \((0,0,1)\). Projection onto the \(yz\)-plane gives a triangle. The fibers over its vertices are two opposite edges of the square and the apex. Projecting further onto the \(z\)-axis leaves the base and the apex as the two endpoint fibers (\figref{projection}). What guarantees two such fibers, and how many can we separate?

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \coordinate (O) at (0,0); \coordinate (X) at (2.54,-.42);
 \coordinate (Y) at (.92,.80); \coordinate (W) at ($(X)+(Y)$);
 \coordinate (Z) at (0,2.28);
 \fill[ink!5] (O)--(X)--(Z)--cycle;
 \fill[ink!11] (Z)--(X)--(W)--cycle;
 \draw[hiddenedge] (O)--(Y)--(Z);
 \draw[fiber,dash pattern=on 3.7pt off 2.2pt] (Y)--(W);
 \draw[edge] (O)--(Z)--(W)--(X);
 \draw[edge,preaction={draw=white,line width=3.15pt}] (X)--(Z);
 \draw[fiber] (O)--(X);
 \foreach \p/\t/\side in {O/0/left,X/e_1/below,Y/e_2/left,W/e_1+e_2/right,Z/e_3/above}{
  \node[point,label={\side:\(\t\)}] at (\p) {};}
 \draw[proj] (4.54,1.31)--(6.17,1.31) node[midway,above=2pt] {\(\pi\)};
 \coordinate (U) at (6.89,-.02); \coordinate (V) at (9.19,-.02); \coordinate (T) at (6.89,2.28);
 \draw[edge,fill=ink!5] (U)--(V)--(T)--cycle;
 \draw[fiber] (U)--(V);
 \foreach \p/\t/\side in {U/{(0,0)}/below,V/{(1,0)}/below,T/{(0,1)}/above}{
  \node[point,label={\side:\(\t\)}] at (\p) {};}
 \draw[proj] (9.68,1.31)--(11.58,1.31) node[midway,above=2pt] {\(\pi'\)};
 \draw[edge] (12.24,-.02)--(12.24,2.28);
 \node[point,label=below:\(0\)] at (12.24,-.02) {};
 \node[point,label=above:\(1\)] at (12.24,2.28) {};
\end{tikzpicture}
\caption{Two Cayley decompositions of a pyramid over the unit square. The map \(\pi(x,y,z)=(y,z)\) contracts each heavy edge to a vertex of the triangle and sends the apex to \((0,1)\). The map \(\pi'(y,z)=z\) contracts the bottom edge. The fibers of \(\pi'\circ\pi\) over \(0,1\) are the square and the apex.}
\label{fig:projection}
\end{figure}

Let \(P\subset\R^d\) be a full-dimensional lattice polytope, the convex hull of finitely many points of \(\Z^d\), and let \(d\ge1\). Put \(n=d+1\). The Ehrhart series defines the \(h^*\)-polynomial of \(P\) by
\[
 \sum_{k\ge0}|kP\cap\Z^d|t^k=\frac{h_P^*(t)}{(1-t)^n}.
\]
The \emph{degree} of \(P\) is \(s=\deg(P)=\deg h_P^*\). By Ehrhart--Macdonald reciprocity \cite{BR}, the numerator for interior points in positive dilates is \(t^nh_P^*(1/t)\).

Thus the \emph{codegree} \(r=\operatorname{codeg}(P)=n-s\) is the least positive integer \(k\) for which \(kP\) contains an interior lattice point. For our pyramid we need \(0<z<k\) and \(0<x,y<k-z\). The first such point is \((1,1,1)\) at \(k=3\), so the pyramid has degree one.

Batyrev and Nill asked in Question~1.13 of \cite{BN} whether, at fixed positive degree, two factors at consecutive lattice heights are guaranteed in all sufficiently high dimensions. They proved that dimension three suffices in degree one. The doubled unit triangle has the same degree, but two consecutive lattice lines cannot contain its vertices. Haase, Nill and Payne \cite{HNP} gave a quadratic bound for the threshold. What is its exact value?

The \emph{lattice width} \(\latwidth(P)\) is the minimum of \(\max_P u-\min_P u\) over nonzero integral linear forms \(u\). A minimizing form is primitive, since dividing its coefficients by a common factor would decrease its range. Thus width one means precisely that two consecutive lattice hyperplanes contain all the vertices.

For degree-two simplices, Hofscheier \cite{Hof} announced with Higashitani that dimension five suffices. The case \(d>2s\) of Theorem~\ref{th:width} settles the conjecture recorded by Haase, Nill and Paffenholz \cite[Conjecture~7.29]{Course}, left open in \cite{Hig} and discussed for thin polytopes in \cite{BKN}.
\Needspace{4\baselineskip}
\begin{samepage}
\begin{theorem}\label{th:width}
If \(d>2s\), then \(\latwidth(P)=1\). If \(d=2s\), then \(\latwidth(P)\le 2\).
\end{theorem}
\end{samepage}
We prove Theorem~\ref{th:width} in Section~\ref{sec:width}. For sharpness, let \(\Delta_d\) be the convex hull of \(0,e_1,\ldots,e_d\), where the \(e_i\) are the standard basis vectors. An interior lattice point of \(2k\Delta_d\) must have positive coordinates of sum less than \(2k\). The all-ones vector works as soon as \(2k\ge d+1\). Thus \(2\Delta_{2s}\), the example in \cite{Course}, has degree \(s\) and twice the width of \(\Delta_{2s}\), namely two. The threshold for two factors is \(2s+1\) for each \(s\ge1\).

Subtracting the minimum from a width-one form maps \(P\) onto the unit segment. To obtain more factors replace the segment by \(\Delta_{\ell-1}\), allowing \(\Delta_0\) to be a point. If an integral affine map, one with integer coefficients, takes \(P\) onto this simplex, it maps every lattice point to a vertex, since these are the only lattice points of the simplex.

Choose a vertex of \(P\) over each image vertex. Their differences from the one over zero lift the standard basis, so the map splits on the lattices. In the resulting coordinates, with \(e_0=0\), we have a \emph{Cayley decomposition}
\[
 P=P_1*\cdots*P_\ell
 =\conv\bigcup_{i=1}^{\ell}\bigl(P_i\times\{e_{i-1}\}\bigr),
 \qquad P_i\subset\R^{n-\ell},
\]
where \(\conv\) denotes convex hull. The factors \(P_i\) are lattice polytopes and may have different dimensions. Conversely, projection onto the last \(\ell-1\) coordinates recovers the map \cite{BN2,DR}. Following Higashitani \cite{Hig}, we count \(\ell\) factors and write \(C(P)\) for the maximum length.

Thus \(\latwidth(P)=1\) if and only if \(C(P)\ge2\). How far can \(C(P)\) fall below \(n\)? The least common ambient dimension of the factors is
\[
 b(P)=n-C(P).
\]
Our pyramid has \(C(P)=3\), since a projection onto a three-dimensional simplex would be invertible and the pyramid has five vertices. Thus \(b(P)=1\).

Dickenstein and Nill \cite{DN} proposed \(b(P)\le2s\) for \(d>2s\) in their Conjecture~1.2 and proved it for smooth polytopes, those whose primitive edge directions at each vertex form a lattice basis. The inequality is automatic for \(d\le2s\). Higashitani \cite{Hig} found counterexamples among simplices for every \(s\ge2\). Which polytopes still satisfy the proposed bound?

We first use the lattice generated by differences of \emph{all} lattice points of \(P\). Put
\[
 \Gamma_P=\langle v-v'\mid v,v'\in P\cap\Z^d\rangle_{\Z},
 \qquad F_P=\Z^d/\Gamma_P .
\]
For \(v\in P\cap\Z^d\), these points generate the affine lattice \(v+\Gamma_P\). Thus \(P\) is \emph{spanning} in the sense of Hofscheier, Katth\"an and Nill \cite{HKN} if and only if \(F_P=0\). For a simplex \(S\), let \(L_S\) be generated by its vertex differences alone. For example, \(2\Delta_d\) is spanning since it contains \(0,e_1,\ldots,e_d\), yet \(L_{2\Delta_d}=2\Z^d\).

\Needspace{12\baselineskip}
\begin{samepage}
\begin{theorem}\label{th:cyc}
Suppose \(F_P\simeq U\times V\times W\), with finite abelian factors of pairwise coprime orders. For primes \(p,q\), let \(U\) be a \(p\)-group and \(V\) an elementary abelian \(q\)-group, each generated by at most two elements. Let \(W\) be cyclic. If
\begin{itemize}
\setlength\itemsep{0pt}
\item \(W\) has odd order,
\item \(U\) is cyclic whenever its order is even and \(V\) is nontrivial, and
\item \(V\) has order two whenever its order is even,
\end{itemize}
then \(b(P)\le2s\). For a simplex \(S\) the bound also holds if \(\Z^d/L_S\) has the same decomposition without the three restrictions on even orders.
\end{theorem}
\end{samepage}
Any factor may be trivial. Here \(|U|\) is a power of \(p\) and \(qv=0\) for all \(v\in V\). For a cyclic quotient take \(U\) to be its Sylow \(2\)-subgroup, \(W\) its odd part and \(V=0\). This includes the spanning case. Taking \(V=W=0\) covers all groups of prime power order on at most two generators. Even two noncyclic factors can occur, as in \((\Z/9\Z)^2\times(\Z/5\Z)^2\).

Why the restrictions on even orders? Eliminating affine relations in Section~\ref{sec:group} can replace a kernel by the fiber of a character at \(1/2\). This fiber can be nonempty only on a group of even order. For the vertices of a simplex there are no relations to eliminate. Section~\ref{sec:cyc} proves Theorem~\ref{th:cyc} and derives Corollary~\ref{cor:gap} on gaps in \(h_P^*\). Section~\ref{sec:codes} shows both equality and failure for \((\Z/2\Z)^3\).

Spanning examples attain equality in every dimension \(d\ge2s\), \(s\ge1\). Indeed, \(2\Delta_{2s}\) is spanning and has width two, hence \(C=1\) and \(b=2s\). A lattice pyramid adds an apex at height one over a base at height zero. Counting by height multiplies the Ehrhart series by \(1/(1-t)\), preserving the degree. Separating the apex adds a factor and restriction to the base loses at most one image vertex. Thus \(C\) increases by one and \(b\) stays fixed.

Without any restriction on \(F_P\), how large can \(b(P)\) be at a given degree? Write
\[
M(s)=\max\{b(P)\mid \deg(P)=s\},
\]
where the dimension varies. For \(s\ge1\), Theorem~1.2 of Haase, Nill and Payne \cite{HNP} gives \(b(P)\le(s^2+19s-4)/2\), so this maximum exists. For Gorenstein polytopes, characterized by a palindromic \(h_P^*\), their Theorem~3.1 gives \(b(P)\le2s-1\) when \(s\ge1\). For \(d>2s\) in this class, Knupfer and Nill \cite[Theorem~2.17]{KN} obtain at least \(n-2s\) factors in independent lattice directions, a free join as in Section~\ref{sec:attain}.

By Nill \cite[Theorem~10]{Nill}, a simplex of degree \(s\ge1\) and dimension at least \(4s-1\) is a lattice pyramid. Removing apices preserves \(b\) and leaves dimension at most \(4s-2\), so \(b\le4s-2\). How can we transfer this bound to arbitrary polytopes? A projection of an inscribed simplex need not extend to \(P\). In our pyramid, \(x+y\) takes only the values zero and one on \(0,e_1,e_2,e_3\), yet the affine relation on the base forces the value two at \(e_1+e_2\).

\Needspace{5\baselineskip}
\begin{samepage}
\begin{theorem}\label{th:reduction}
For every \(P\) there is a lattice simplex \(S\) of the same dimension with \(\deg(S)\le s\) and \(C(S)\le C(P)\). For each \(s\ge0\), the maximum \(M(s)\) is attained by a simplex of degree exactly \(s\).
\end{theorem}
\end{samepage}
Since the dimensions agree, \(C(S)\le C(P)\) gives \(b(P)\le b(S)\). The point is to construct \(S\) so that every Cayley decomposition of \(S\) lifts to \(P\). Section~\ref{sec:group} eliminates affine relations one at a time, preserving integrality. Section~\ref{sec:restore} restores the dimension without increasing the degree. In Section~\ref{sec:attain} we prove the second assertion and determine the minimum of \(C(P)\) at fixed degree in sufficiently high dimension.

How close can \(M(s)\) come to \(4s\)? Let \(M_{\rm e}(s)\) be the same maximum over \emph{empty simplices}, those whose only lattice points are their vertices. For such a simplex \(S\), the linear coefficient of \(h_S^*\) is \(|S\cap\Z^d|-n=0\), ruling out degree one. All other degrees occur (Section~\ref{sec:codes}).
\Needspace{8\baselineskip}
\begin{samepage}
\begin{theorem}\label{th:asym}
As \(s\to\infty\) through the integers,
\begin{equation}\label{eq:bounds}
 \left(\frac{3}{2^{2/3}}-o(1)\right)(4s)^{2/3}
 \le 4s-M(s)\le 4s-M_{\rm e}(s)
 \le \bigl(3^{2/3}+o(1)\bigr)(4s)^{2/3}(\log s)^{1/3}.
\end{equation}
\end{theorem}
\end{samepage}
Here \(\log\) is the natural logarithm. Since \(C(P)-(n-4s)=4s-b(P)\), the left side of \eqref{eq:bounds} guarantees extra factors beyond \(n-4s\) for every polytope of degree \(s\). The right side bounds this gain from above for some empty simplex at each sufficiently large degree.

In Conjecture~5.4 of \cite{Hig}, Higashitani proposed \(b(P)\le\lfloor(17s-4)/6\rfloor\) for \(d>(17s-4)/6\). Both maxima in \eqref{eq:bounds} are asymptotic to \(4s\), exceeding the proposed bound by \((7/6+o(1))s\). Since \(d\ge b(P)\), maximizers meet the dimension hypothesis for all large \(s\). Section~\ref{sec:bch} gives explicit counterexamples, one with \(127\) vertices.

To prove the lower bound in \eqref{eq:bounds} we seek disjoint zero sums among the coordinate characters of a simplex. The degree controls the whole list. Once we have used some characters, what information remains about the others? Section~\ref{sec:mom} gives a change of measure that limits the contribution of those removed. Section~\ref{sec:random} constructs the empty simplices for the upper bound.

The width argument also applies to \emph{thin} simplices, those whose local \(h^*\)-polynomial vanishes. For a simplex this means that each element of its group has a zero coordinate. In Section~\ref{sec:thin} we explain this criterion, bound the width by two, answer Question~1.4 and prove Conjectures~1.5 and~1.6 of Kurylenko \cite{Ku}. Section~\ref{sec:codeg} compares the width theorem with criteria from adjunction theory.

\medskip
\pdfbookmark[2]{Lean 4 formalization}{formalization}
\noindent\textbf{Lean 4 formalization.}
The supplement at \url{https://doi.org/10.5281/zenodo.25258121} contains the Lean~4 statements and proofs of all eleven numbered results. The formalization includes the Ehrhart numerator from lattice point counts, the toric construction through closed points of the dense torus in Section~\ref{sec:width}, the character sum estimate in Section~\ref{sec:bch} and the bound on the number of rows in Section~\ref{sec:random}. The module \texttt{Cayley.Diagrams} verifies calculations used in the figures. Some proofs differ from those given here. The local \(h^*\)-polynomial is treated only for simplices. Ito's equivalence involving Seshadri constants and the open questions lie outside the formalization.
\section{Eliminating affine relations}\label{sec:group}
A partition gives a projection precisely when each block indicator extends to an integral affine function. On the square in \figref{projection} the four values must respect an affine relation. On \(2\Delta_2\) the values \(0,1,0\) at \(0,2e_1,2e_2\) determine \(x/2\), which fails integrality at \(e_1\). We will test both conditions on one group.

Write \(P\cap\Z^d=\{v_1,\ldots,v_m\}\), let \(k_0=m-n\) and form the integer matrix \(A\) with columns \(p_i=(v_i,1)\). We call the last coordinate the height. A character is a continuous homomorphism into the circle group \(\T=\R/\Z\), written additively. Put
\[
 K=\ker(A:\T^m\longrightarrow\T^n),
 \qquad \chi_i(x)=x_i \quad (x\in K).
\]
A real lift of \(x\in K\) therefore maps to an integer vector. The last row of \(A\) gives \(\sum_i\chi_i=0\).

The matrix \(A\) has rank \(n\). Choose unimodular matrices \(R,Q\) putting \(RAQ\) in Smith normal form, with diagonal entries \(d_1,\ldots,d_n>0\) and \(k_0\) zero columns. For \(x=Qy\), membership in \(K\) requires \(d_jy_j=0\) in \(\T\) for \(j\le n\) and leaves the last \(k_0\) entries free. Hence
\[
 K\simeq\T^{k_0}\times F,\qquad
 F\simeq\bigoplus_{j=1}^n\Z/d_j\Z\simeq\Z^n/A\Z^m\simeq\Z^d/\Gamma_P .
\]
For the last isomorphism, subtract \(p_1\) from all other columns and use its last entry to clear \(v_1\). The remaining columns generate \(\Gamma_P\times\{0\}\). We use this identification of \(F\) with \(F_P\).

\Needspace{8\baselineskip}
\begin{samepage}
\begin{lemma}\label{lem:part}
An integer list \(u_1,\ldots,u_m\) consists of the values of an integral affine function at the \(v_i\) if and only if \(\sum_i u_i\chi_i=0\) on \(K\). Consequently \(C(P)\) is the largest number of blocks in a partition of the indices into nonempty sets \(I\) with \(\sum_{i\in I}\chi_i=0\).
\end{lemma}
\end{samepage}
\begin{proof}
In Smith coordinates \(u\cdot x=w\cdot y\) with \(w=Q^{\mathsf T}u\). This vanishes modulo one on \(K\) exactly when the coefficients of the free coordinates are zero and \(d_j\mid w_j\) for \(j\le n\), since \(y_j\) then ranges over the multiples of \(1/d_j\). Equivalently \(w\in(RAQ)^{\mathsf T}\Z^n\), or \(u\in A^{\mathsf T}\Z^n\). The latter image consists precisely of the evaluations of integral affine functions.

Call a nonempty index set whose characters sum to zero a \emph{zero-sum block}. Apply the criterion to the indicators of the blocks in such a partition. The functions sum to one since they do so on an affinely spanning set. They map the lattice points onto the unit vectors, one per block. Dropping the last coordinate identifies their convex hull with the standard simplex. Conversely, the barycentric coordinates of an integral affine projection onto the standard simplex give the indicators.
\end{proof}

The last \(k_0\) columns of \(Q\) form a basis of the real kernel of \(A\). Transposing this submatrix gives the Gale vectors as columns. On \(\T^{k_0}\) they must sum to zero in each block, the affine criterion of Padrol \cite[Proposition~7.22]{Pad}. See also Cattani and Dickenstein \cite{CD} for spanning configurations, with length \(\ell-1\) for \(\ell\) factors. The test on \(F\) imposes integrality.

For simplices one can use just the vertices, which determine the map and its image. Higashitani \cite[Proposition~5.1]{Hig} credits Hofscheier for this case and notes that it may be folklore. Using all lattice points retains the quotient by \(\Gamma_P\).

How does the degree restrict the characters? Write \(\fr t\in[0,1)\) for the representative of \(t\in\T\). For \(x\in K\), the sum \(\sum_i\fr{\chi_i(x)}p_i\) is integral. Subtracting it from \(\sum_i p_i\) gives an interior lattice point of the cone over \(P\), since every coefficient \(1-\fr{\chi_i(x)}\) is positive. Its height \(m-\sum_i\fr{\chi_i(x)}\) is at least the codegree \(n-s\), so
\begin{equation}\label{eq:start}
 \sum_{i=1}^m\fr{\chi_i(x)}\le k_0+s\qquad(x\in K).
\end{equation}

Return to the pyramid. The two diagonals of the base have the same midpoint, giving the relation in \figref{pyr}. Its coefficient vector generates the integer kernel of \(A\) since \(k_0=1\) and it is primitive. We have \(F=0\) since \(0,e_1,e_2,e_3\in P\), so \(K\simeq\T\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \coordinate (a) at (0,0); \coordinate (b) at (2.08,0);
 \coordinate (c) at (0,2.08); \coordinate (d) at (2.08,2.08);
 \draw[edge] (a)--(c) (b)--(d);
 \draw[fiber] (a)--(b) (c)--(d);
 \draw[ink!65,thin,dashed] (a)--(d) (b)--(c);
 \foreach \p/\side/\t in {a/left/O,b/right/X,c/left/Y,d/right/W}
    {\node[\side=2pt] at (\p) {\(\t\)};}
 \foreach \p in {a,d} {\fill[ink] (\p) circle (2.32pt);}
 \foreach \p in {b,c} {\draw[ink,fill=white,line width=.72pt] (\p) circle (2.18pt);}
 \node[anchor=west] at (3.51,1.02) {\(\displaystyle
 \begin{array}{c@{\hspace{1.3em}}rrrrr}
      &O& X&Y&W&Z\\
 \midrule
  x+y &0&1&1&2&0\\[1pt]
  \chi_i&u&-u&-u&u&0\\
  \end{array}\)};
 \node at (11.44,1.04) {\(\begin{aligned}
  O+W&=X+Y,\\
  0+2&=1+1,\\
  \chi_O+\chi_X&=\chi_Y+\chi_W=0.
 \end{aligned}\)};
\end{tikzpicture}
\caption{The base of \figref{projection} with \(O=0,\ X=e_1,\ Y=e_2,\ W=e_1+e_2\). The apex is \(Z=e_3\). The filled and open dots have opposite signs in the affine relation. The values of \(x+y\) obey this relation but give three levels. On each heavy edge the two characters cancel for every \(u\in\T\).}
\label{fig:pyr}
\end{figure}

Pairing opposite signs along the two horizontal edges recovers three factors. If instead we merge the four corners, both remaining characters vanish. We can still lift any partition of this shorter list by keeping the base together, but we lose one possible factor.

Merging the base costs three entries while eliminating just one circle. We will need two more coordinates to form a simplex of the original dimension in Section~\ref{sec:restore}. In general, merging \(h\) blocks to eliminate a circle leaves \(h-2\) coordinates to restore.

Suppose \(k\) circles remain and the indices form \(\ell\) blocks. The block sums of the original characters factor through a common surjection \(K\to\T^k\times F\). Write \(\alpha_i\) for the character of block \(i\) and \(a_i\in\Z_{\ge0}\) for the number of coordinates to restore in it. To average over a circle we center and rescale the fractional part. Put
\[
 g(t)=2\fr t-1,\qquad
 t_i(x)=\alpha_i(x)-a_i/2,\qquad \delta=n-2s .
\]
Away from the integers, \(g(t)=2B_1(t)\) for the periodic Bernoulli function of \cite{BH}. We take \(g(0)=-1\) to count zeros. Why subtract \(a_i/2\)? In Section~\ref{sec:restore} each restored coordinate takes the value \(0\) or \(1/2\). The same half turn arises here from the parity of the number of blocks we merge. We will maintain
\begin{equation}\label{eq:inv}
 \ell+\sum_i a_i=n+k,\qquad
 \sum_i g(t_i(x))\le k-\delta
 \quad(x\in\T^k\times F).
\end{equation}
The characters sum to zero. On \(\T^k\) they are integer linear forms modulo one with coefficient vectors spanning \(\R^k\). Initially \(k=k_0\), the blocks are singletons and \(a_i=0\). Since \(x=Qy\), these vectors are the Gale vectors above, of rank \(k_0\). Doubling \eqref{eq:start} and subtracting \(m=n+k_0\) gives \eqref{eq:inv}.

\Needspace{12\baselineskip}
\begin{samepage}
\begin{lemma}\label{lem:elim}
Let \(k>0\). Suppose that \eqref{eq:inv} holds, the characters sum to zero and their coefficient vectors span \(\R^k\). Choose a hyperplane spanned by \(k-1\) independent coefficient vectors, using \(\{0\}\) for \(k=1\). Let \(J\) index the vectors outside it and set \(h=|J|\). Then \(h\ge2\). On taking the quotient by the circle in the direction of a primitive integral normal, replace the blocks in \(J\) by one block with
\[
 \alpha=\sum_{i\in J}\alpha_i,\qquad a=\sum_{i\in J}a_i+h-2 .
\]
The \(\ell-h+1\) resulting characters satisfy the same hypotheses with \(k-1\) circles. Every integral relation among them lifts by repeating the coefficient of the new block on \(J\).
\end{lemma}
\end{samepage}
\begin{proof}
Extend the primitive normal to a basis of \(\Z^k\). In these coordinates write \(\alpha_i(u,y)=b_i u+\gamma_i(y)\), with \(u\in\T\) and \(y\in\T^{k-1}\times F\). Thus \(b_i\ne0\) exactly on \(J\). We have \(J\ne\varnothing\) by rank and \(\sum_{i\in J}b_i=0\) by the zero sum. Hence \(h\ge2\) and \(\alpha\) factors through the projection forgetting \(u\). The new characters still sum to zero. Pulling a relation back along this projection repeats the coefficient of the merged block.

Fix \(y\). Multiplication by each \(b_i\ne0\) preserves uniform measure on the circle and \(g\) has mean zero. The sum over \(J\) has mean zero and is nonnegative for some \(u\). Its residue modulo two is independent of \(u\). Indeed, \(2\fr t\equiv2t\pmod2\) for any real lift of \(t\), so
\[
 \sum_{i\in J} g(t_i(u,y))
 \equiv 2\fr{\alpha(y)}-\sum_{i\in J}a_i-h
 \equiv 2\fr{\alpha(y)-a/2} \pmod 2 .
\]
The last expression lies in \([0,2)\) and equals \(1+g(\alpha(y)-a/2)\). At the chosen \(u\) the sum is nonnegative, hence at least this large. The other terms are independent of \(u\), so replacing the sum by \(g(\alpha(y)-a/2)\) lowers the upper bound by one.

Losing \(h-1\) blocks and gaining \(h-2\) missing coordinates preserves the count in \eqref{eq:inv}. The \(k-1\) independent vectors retain their rank upon deletion of their zero first coordinate.
\end{proof}

By Lemma~\ref{lem:part}, repeating coefficients lifts a zero-sum partition at any stage to one of the same length for \(P\). At the boundary \(d=2s\) we will also need coefficients other than zero and one. The next step uses the behavior of \(g\) under reflection in \figref{pair}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=4.91cm,y=.94cm,font=\small,line cap=round,line join=round]
\foreach \j/\dx in {0/0,1/7.24}{
 \begin{scope}[xshift=\dx cm,yshift=\j*.94cm]
 \ifnum\j=0
   \draw[proj] (-.09,0)--(1.13,0) node[right] {\(t\)};
 \else
   \draw[proj] (1.015,0)--(1.13,0) node[right] {\(t\)};
 \fi
 \draw[proj] (0,-1.29-\j)--(0,1.36-\j);
 \foreach \i in {0,1} {
  \draw[ink!45,densely dotted] (\i,1-\j)--(\i,-1-\j);
 }
 \ifnum\j=0
  \draw[sea,line width=1.05pt] (0,-1)--(1,1);
  \draw[ink,line width=.95pt,dash pattern=on 3pt off 1.7pt] (0,1)--(1,-1);
  \node[anchor=south west,inner sep=1pt] at (.61,.86) {\(g(t)\)};
  \node[anchor=south east,inner sep=1pt] at (.421,.86) {\(g(-t)\)};
  \node[left=2.5pt] at (0,1) {\(1\)};
  \node[left=2.5pt] at (0,-1) {\(-1\)};
  \node[below left=1pt] at (0,0) {\(0\)};
  \node[below right=1pt] at (1,0) {\(1\)};
  \node[above=.6pt] at (.5,-1.99) {(a)};
  \foreach \i in {0,1}{
   \fill[ink] (\i,-1) circle (2.17pt);
   \draw[ink,line width=.85pt,fill=white] (\i,1) circle (2.17pt);
  }
 \else
  \begin{scope}
   \draw[sea,line width=1.07pt] (0,0)--(1,0);
   \node[above=3pt] at (.5,0) {\(g(t)+g(-t)\)};
   \node[above left=1.1pt] at (0,0) {\(0\)};
   \node[above right=1.1pt] at (1,0) {\(1\)};
   \node[left=2.5pt] at (0,-2) {\(-2\)};
   \foreach \i in {0,1}{
    \draw[ink,line width=.85pt,fill=white] (\i,0) circle (2.17pt);
    \fill[ink] (\i,-2) circle (2.17pt);
   }
  \end{scope}
  \node[above=.6pt] at (.5,-2.99) {(b)};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{One period of \(g(t)=2\{t\}-1\). In (a), \(g(t)\) and \(g(-t)\) cancel away from the integers. Both take the value \(-1\) at the endpoints (filled dots). In (b), the sum gives weight \(-2\) to a zero modulo one.}
\label{fig:pair}
\end{figure}

After eliminating all circles, we can count zeros on \(F\). Since each \(a_i\) is an integer, \(t_i(-y)=-t_i(y)\) modulo one. The sum \(g(t)+g(-t)\) is zero except at \(t=0\) in \(\T\), where it is \(-2\). Adding \eqref{eq:inv} at \(y\) and \(-y\) gives
\begin{equation}\label{eq:zero}
 \#\{i:t_i(y)=0\}\ge \delta=n-2s\qquad(y\in F).
\end{equation}
The vanishing indices may depend on \(y\). For the pyramid \(a=2\) on the base and \(a=0\) at the apex. Both shifted arguments vanish, giving equality in \eqref{eq:zero}.

\section{Two consecutive hyperplanes and the boundary case}\label{sec:width}
By Lemma~\ref{lem:part} we seek a nonconstant list of integer coefficients giving a relation among the characters. Its range bounds the width. When \(\delta=n-2s\ge2\), we can omit one factor from a vanishing product and still obtain a zero sum. At \(\delta=1\) we may have to stop the elimination early to keep two blocks.

For \(t\in\T\) put \(\ee(t)=\exp(2\pi\mathrm i t)\). Write \(\E\) for expectation under the uniform measure on a finite group or torus. A nonzero character \(\chi\) satisfies \(\E\ee(\chi)=0\). Indeed, translation by a point where \(\chi\) is nonzero preserves the average and multiplies it by a number different from one.

\begin{proof}[Proof of Theorem~\ref{th:width}]
Suppose first that \(d>2s\), so \(\delta\ge2\). Eliminate all circles and omit the first index. At least one argument still vanishes at each \(y\), so
\[
 \prod_{i=2}^\ell \bigl(1-\ee(\alpha_i(y)-a_i/2)\bigr)=0
 \qquad(y\in F).
\]
Expand and average over \(F\). The empty set contributes one and the shifts give constant signs. Since terms with nonzero character sum have average zero, some nonempty subset of \(\{2,\ldots,\ell\}\) sums to zero. Its complement contains index \(1\) and also sums to zero. Lifting both blocks gives width one by Lemma~\ref{lem:part}.

Suppose now that \(d=2s\), so \(\delta=1\). We need to keep two blocks. For instance, full elimination for \(2\Delta_{2s}\) leaves just one, since \(F\) is trivial and two blocks would give width one.

Initially \(\ell=n+k_0\ge k_0+2\). While \(k>0\) and some \(k\) coefficient vectors are dependent, extend their span to a hyperplane using vectors of the list. Apply Lemma~\ref{lem:elim}. The \(k\) chosen blocks survive alongside the merged block, so \(\ell\ge k+2\) holds with the new \(k\). At termination every \(k\) vectors are independent if \(k>0\), and \eqref{eq:inv} gives
\begin{equation}\label{eq:saw}
 \sum_{i=1}^{\ell}g(t_i(x))\le k-1 .
\end{equation}

To see why we stop here, consider \(2\Delta_2\) in \figref{mid}(a). In the order \(O,A,B,C,D,E\), solving \(Ax=0\) on the torus gives
\[
 (u+v+w,\ u,\ v,\ -2u-w,\ -2v-w,\ w),\qquad u,v,w\in\T .
\]
The characters at \(B,D,E\) are independent of \(u\). Eliminating \(u\) merges \(O,A,C\) into one block with character \(v\), the same as at \(B\). We can thus eliminate \(w\) by merging \(D,E\). We stop with \(k=1\) in \figref{mid}(b). The sum in \eqref{eq:saw} is \(g(v-1/2)+g(v)+g(-2v)\). Since \(g(v-1/2)+g(v)=g(2v)\), the sum is zero except at \(0,1/2\), where it is \(-2\). The repeated character gives the relation in \figref{mid}(c). Eliminating \(v\) would leave only one block.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \foreach \k/\dx in {0/0,1/5.15,2/10.3}{
 \begin{scope}[xshift=\dx cm,x=1.15cm,y=1.15cm]
  \coordinate (O) at (0,0); \coordinate (C) at (1,0); \coordinate (A) at (2,0);
  \coordinate (D) at (0,1); \coordinate (E) at (1,1); \coordinate (B) at (0,2);
  \fill[ink!4] (O)--(A)--(B)--cycle;
  \draw[edge] (O)--(A)--(B)--cycle;
  \ifcase\k
   \draw[ink!68,thin,dashed] (C)--(D)--(E)--cycle;
   \foreach \p/\q in {O/left,C/below,A/right,B/above,D/left,E/above right}
    {\node[\q=1.2pt] at (\p) {\(\p\)};}
   \node at (1,-.81) {(a)};
  \or
   \draw[fiber] (O)--(A) (D)--(E);
   \node[below=1.5pt] at (C) {\((v,1)\)};
   \node[above=1.4pt] at (B) {\((v,0)\)};
   \node[above right=1pt] at (E) {\((-2v,0)\)};
   \node at (1,-.81) {(b)};
  \or
   \draw[sea,semithick,dashed] (-.38,1)--(1.31,1) (-.38,2)--(.31,2) (-.38,0)--(2,0);
   \node[right,inner sep=1pt] at (2.23,0) {\(+1\)};
   \node[right,inner sep=1pt] at (1.39,1) {\(0\)};
   \node[right,inner sep=1pt] at (.39,2) {\(-1\)};
   \node at (1,-.81) {(c)};
  \fi
  \foreach \p in {O,A,B,C,D,E}{\node[point] at (\p) {};}
 \end{scope}}
\end{tikzpicture}
\caption{Where to stop on \(2\Delta_2\). In (a), \(O=0,\ A=2e_1,\ B=2e_2\) and \(C,D,E\) are the midpoints. In (b), the labels give \((\alpha_i,a_i)\) after merging \(O,A,C\) and then \(D,E\). In (c), the two equal characters \(v\) give coefficients \(+1,-1\), with \(0\) on the middle row. The resulting form \(1-y\) has width two.}
\label{fig:mid}
\end{figure}

We return to the general proof. If \(k=0\), some \(t_i\) vanishes at each point by \eqref{eq:zero}. Doubling the first argument preserves the vanishing of the product and will distinguish the first coefficient. Thus
\[
 (1-\ee(2t_1))\prod_{i=2}^{\ell}(1-\ee(t_i))=0.
\]
Some nonempty subset again contributes to the average. Since \(2t_1=2\alpha_1\) modulo one, selecting the first factor gives coefficient two there and at most one elsewhere. Omitting it gives zero there and one somewhere else. Either way \(\ell\ge2\) gives a nonconstant relation of range at most two.

If \(k=1\), write \(\alpha_i(u,y)=b_i u+\gamma_i(y)\). All \(b_i\ne0\), so the nonpositive sum in \eqref{eq:saw} has mean zero and vanishes almost everywhere. Choose \(i\) minimizing \(|b_i|\). Multiply the sum by \(\ee(-\alpha_i)=(-1)^{a_i}\ee(-t_i)\) and average. Since \(t_i\) is uniform on the circle, its term contributes
\[
 (-1)^{a_i}\int_0^1(2t-1)\ee(-t)\,dt
 =-\frac{(-1)^{a_i}}{\pi\mathrm i}\ne0 .
\]
Some \(j\ne i\) must therefore give a nonzero average. Translation by \(z\in\ker\alpha_j\) fixes \(g(t_j)\) and multiplies this average by \(\ee(-\alpha_i(z))\). Hence \(\alpha_i(z)=0\). Taking \(z=(1/b_j,0)\) gives \(b_j\mid b_i\). Since \(0<|b_i|\le|b_j|\), we have \(b_i=\sigma b_j\) with \(\sigma=\pm1\). For any \(y\), choose \(u\) with \(b_j u=-\gamma_j(y)\). Then \(\alpha_i(u,y)=0\) gives \(\gamma_i(y)=\sigma\gamma_j(y)\). Thus \(\alpha_i=\sigma\alpha_j\). Since \(\ell\ge3\), the coefficients \(1,-\sigma\) on these blocks and zero elsewhere give a nonconstant relation.

We rule out \(k\ge2\) by finding a sum of absolute value at most one whose second moment exceeds one. Fix the finite coordinate at zero. The first \(k-2\) rows of the coefficient matrix are independent. Solve \(t_1=\cdots=t_{k-2}=0\) at \(x_0\) by solving real equations. Put a basis of their common real kernel in the two columns of \(B\), using integer vectors by clearing denominators. For \(u\) uniform on \(\T^2\), take \(x=x_0+Bu\). Any two remaining arguments are jointly uniform on \(\T^2\). Indeed, their rows together with the first \(k-2\) are independent. Multiplying the two rows by \(B\) gives a nonsingular integer matrix, hence a surjection of tori preserving uniform measure.

Almost surely none of the remaining arguments vanishes. Write \(S(x)=\sum_{i=k-1}^\ell g(t_i(x))\) at such a point. By independence of the first \(k-2\) rows we can perturb \(x\) by \(O(\varepsilon)\) to make each of the first \(k-2\) arguments equal to \(-\varepsilon\). As \(\varepsilon\downarrow0\), each such term tends to one (\figref{pair}(a)) and the remaining terms are continuous. Thus \eqref{eq:saw} gives \(S(x)\le1\), directly if \(k=2\). Repeating the argument at \(-x\) gives \(-S(x)\le1\), since \(t_i(-x)=-t_i(x)\) and \(g\) is odd off zero. But pairwise independence, mean zero and \(\int_0^1g(t)^2\,dt=1/3\) give
\[
 1\ge\E S^2=(\ell-k+2)/3\ge4/3 ,
\]
a contradiction.
\end{proof}

Ito's Theorems~1.2 and~1.3 \cite{Ito} give a geometric interpretation on the normal polarized toric variety of \(P\) over \(\mathbb C\), formed from all lattice points in the cone. For \(j\ge1\), \(C(P)\ge j+1\) means that through a general point passes a projective \(j\)-space on which the polarization restricts to the hyperplane bundle. Indeed, we can group factors to obtain exactly \(j+1\). Thus for \(d>2s\) the variety is covered by lines. Equivalently the Seshadri constant at a very general point is one. This constant is the infimum of degree divided by multiplicity over curves through the point.

Width two at \(d=2s\) also occurs beyond simplices. For every \(s\ge2\) take the convex hull of
\[
 0,\ e_2,\ 2e_1-e_2,\ 2e_1,\ 2e_3,\ e_2+2e_4,\ 2e_j\quad(5\le j\le d).
\]
The first four form a parallelogram. Each further point adds a new direction, giving \(d+2\) vertices. The midpoints \(e_1,e_3,e_2+e_4\) and \(e_j\) for \(j\ge5\), together with \(0,e_2\), show that the polytope is spanning. Its first coordinate has width two. Since \(u(0)=0\), an integral linear form \(u\) of width one takes values in \(\{0,1\}\) on the vertices after a possible change of sign. The value at \(2e_1\) forces the first coefficient to vanish, those at \(e_2,2e_1-e_2\) force the second, and the remaining vertices force all the others.

For an interior point \(x\) of the \(k\)-th dilate the coefficients of the apices are \(x_j/2>0\) for \(j\ge3\). Subtracting their contributions leaves \(x_1 e_1+(x_2-x_4/2)e_2=\alpha e_2+\beta(2e_1-e_2)\) in the interior of the base dilated by \(L\). Thus we need
\[
 0<\alpha,\beta<L,\qquad
 L=k-\tfrac12\sum_{j=3}^d x_j,\qquad
 \beta=x_1/2,\qquad \alpha=x_2+\beta-x_4/2 .
\]
Suppose \(x\) is integral and \(k\le s\). Since \(d=2s\), we have \(L\le1\), with equality only for \(k=s\) and \(x_3=\cdots=x_d=1\). But \(L\) and \(\beta\) are multiples of \(1/2\), so \(0<\beta<L\) forces \(L=1,\ \beta=1/2\). Then \(\alpha=x_2\) cannot lie strictly between zero and one (\figref{slices}(a)). For \(k=s+1\) the all-ones vector is interior (\figref{slices}(b)). Thus the codegree is \(s+1\), giving degree \(s\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\foreach \j/\dx in {1/0,2/7.28}{
 \begin{scope}[xshift=\dx cm,x=.705cm,y=.705cm]
  \draw[proj,thin,ink!66] (-1.36,0)--(5.54,0) node[ink,right=1pt] {\(x_1\)};
  \draw[proj,thin,ink!66] (0,-2.28)--(0,3.42) node[ink,above=1pt] {\(x_2\)};
  \draw[edge,fill=sea,fill opacity=.095] (0,.5)--(2*\j,.5-\j)--(2*\j,.5)--(0,.5+\j)--cycle;
  \draw[fiber] (1,0)--(1,\j);
  \foreach \u in {-1,0,...,5}{\foreach \v in {-2,-1,...,3}{
   \pgfmathtruncatemacro{\hit}{(\u>=0) && (\u<=2*\j) && (2*\v+\u>=1) && (2*\v+\u<=1+2*\j)}
   \ifnum\hit=1 \fill[ink] (\u,\v) circle (1.95pt);
   \else \fill[ink!58] (\u,\v) circle (1.03pt);
   \fi}}
  \draw[ink,line width=.64pt] (1,1) circle[radius=4.55pt];
  \node[below left,inner sep=2pt] at (0,0) {\(0\)};
  \node[below=1pt] at (1,0) {\(1\)};
  \node[left=1.5pt] at (0,1) {\(1\)};
  \ifnum\j=1
    \node at (2,-2.93) {(a) \(k=s,\ L=1\)};
  \else
    \node at (2,-2.93) {(b) \(k=s+1,\ L=2\)};
  \fi
 \end{scope}}
\end{tikzpicture}
\caption{Sections of \(kP\) at \(x_3=\cdots=x_d=1\). In (a), an interior lattice point would have \(x_1=1\), but the highlighted segment joins consecutive lattice points \((1,0)\) and \((1,1)\). In (b), the circled point \((1,1)\) lies strictly inside the longer segment. It gives the all-ones vector in the interior of \((s+1)P\).}
\label{fig:slices}
\end{figure}

\section{The lattice generated by the lattice points}\label{sec:cyc}
If \(P\) is spanning, all characters left after elimination are zero, giving at least \(\delta=n-2s\) blocks by \eqref{eq:zero}. For other quotients we first average the count in \eqref{eq:zero}, then keep track of which arguments vanish together.

For a sequence \(A=(g_i)\) in a finite abelian group write \(\ord(g_i)\) for the least positive \(m\) with \(mg_i=0\), so \(\ord(0)=1\). Its \emph{cross number} is \(\mathsf{k}(A)=\sum_i1/\ord(g_i)\) \cite{Gir}. A character takes each value in its image equally often. Its image has size equal to its order, so the probability of any given value is at most the corresponding summand.

\Needspace{6\baselineskip}
\begin{samepage}
\begin{lemma}\label{lem:orders}
Let \(H\) be a finite abelian \(p\)-group generated by at most two elements. Every sequence \(A=(g_1,\ldots,g_m)\) in \(H\) of sum zero admits a partition into at least \(\lfloor\mathsf{k}(A)\rfloor\) nonempty blocks of sum zero.
\end{lemma}
\end{samepage}
\begin{proof}
By the structure theorem we can embed \(H\) in \((\Z/p^e\Z)^2\) for some \(e\ge1\), preserving orders and zero sums. While the cross number is at least three, remove a nonempty zero sum of cross number at most one. Indeed, for a sequence without such a block, Girard's rank two bound \cite[Theorem~3.5]{Gir} gives at most \(3\sum_{j=1}^e(p-1)/p^j=3(1-p^{-e})<3\).

The remainder sums to zero and has cross number less than three. If its cross number is at least two, it splits into two nonempty zero-sum blocks. Indeed, a \emph{minimal} zero sum, one with no proper nonempty zero sum, has cross number at most \(2-p^{-e}\) in \((\Z/p^e\Z)^2\) by Chapman and Geroldinger \cite[Theorem~4]{CG}. Below two, take the whole remainder if nonempty. Each removal reduced the floor of the cross number by at most one, proving the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cyc}]
We may suppose \(\delta=n-2s>0\). For \(F_P\) eliminate all circles as in Section~\ref{sec:group}. For \(\Z^d/L_S\) use the vertices alone. The cone argument still applies and there are no circles, since the vertices are affinely independent. In both cases we have characters \(\alpha_i\) of \(U\times V\times W\) with sum zero. By \eqref{eq:zero} each point belongs to at least \(\delta\) of the sets
\[
 H_i=\{x:\alpha_i(x)=a_i/2\}.
\]
For \(\Z^d/L_S\) all \(a_i=0\). We seek at least \(\delta\) disjoint nonempty zero sums. The remaining characters together have sum zero and may be added to any one block.

Fix a generator \(g\) of \(W\). If \((u,v,g)\in H_i\), then
\[
 \alpha_i(0,0,g)=a_i/2-\alpha_i(u,v,0).
\]
The order on the left divides \(|W|\). On the right it divides \(2|U||V|\), or even \(|U||V|\) when we use only the vertices. By coprimality both sides are zero. Thus the indices with \(\alpha_i\) trivial on \(W\) still cover \(U\times V\) at least \(\delta\) times.

Suppose first that \(V\) is trivial. Averaging the multiplicity over \(U\) shows that the characters trivial on \(W\) have cross number at least \(\delta\). If there are other characters, replace them by their sum, also trivial on \(W\). The new list sums to zero in the character group of \(U\), which is isomorphic to \(U\) by decomposition into cyclic groups. Lemma~\ref{lem:orders} gives the required blocks after expanding the possible extra term.

\Needspace{7\baselineskip}
Suppose now that \(V\) is nontrivial. The conclusion of Lemma~\ref{lem:orders} can fail at two primes. For instance, in \(\Z/3\Z\times\Z/6\Z\) the sequence
\[
 (0,1),\ (0,3),\ (0,4),\ (1,0),\ (1,0),\ (1,4)
\]
has sum zero and cross number two. By the first coordinate a zero sum uses all or none of the last three terms. Among the first three no nonempty subset sums to zero, so the sequence is minimal.

Retain only characters trivial on \(W\) and discard empty \(H_i\). For any subfamily covering \(U\times V\), the product of \(1-\ee(\alpha_i-a_i/2)\) over its indices vanishes identically. As in Theorem~\ref{th:width}, expansion and averaging give a nonempty zero sum \emph{among} these indices. Thus it suffices to find \(\delta\) covers with disjoint index sets.

Identify the retained \(H_i\) with subsets of \(U\times V\). Each is a product of a fiber in \(U\) and a fiber in \(V\). Indeed, subtracting a point of \(H_i\) gives two character values whose sum is zero. Coprimality forces each to vanish. In the original equation the value on any odd-order factor must be zero, since the shift has order at most two and the other factor has coprime order.

We will test the cover on a product of subsets of \(U\) and \(V\). We want the \(U\)-fibers through a test point to be nested, and all proper \(V\)-fibers through it to coincide.

On a factor \(A\) of odd order, or on either factor in the vertex case, the fibers are kernels. Test the elements \(x\) that belong to a generating pair of \(A\). Kernels through \(x\) are nested since \(A/\langle x\rangle\) is cyclic of prime power order. For \(A=V\) the quotient has order at most \(q\), so the proper kernels through \(x\) coincide.

These tests suffice because every element is a multiple of a test element. For a generating pair \(a,b\), write a nonzero element as \(ha+kb\). Divide \(h,k\) by their greatest common divisor. By B\'ezout's identity the new coefficients form the first row of a unimodular matrix, so the resulting combination belongs to a generating pair. Zero is a multiple of \(a\).

For \(F_P\) a fiber on an even-order factor may be a coset, so we test every element. As \(V\ne0\), the hypotheses make this factor cyclic of prime power order. Fibers through a point are translates by that point of nested subgroups. If the factor is \(V\), it has order two and its proper fibers are singletons.

Restrict the \(H_i\) to the product of the test sets, keeping multiplicities. Sort the nonempty restrictions into two families according as the original \(V\)-fiber is all of \(V\) or is proper. Within either family, sets through a test point have the same \(V\)-fiber and nested \(U\)-fibers. Each family is therefore \emph{laminar}, meaning that any two sets are nested or disjoint.

Order each family by nonincreasing size, breaking ties arbitrarily. Give each set rank one plus the number of earlier sets in its family containing it. At a point of multiplicity \(j\) the sets in that family through the point form a chain of ranks \(1,\ldots,j\).

Color the first \(\delta\) ranks \(1,\ldots,\delta\) in the first family and \(\delta,\ldots,1\) in the second. Leave higher ranks aside. At a test point with multiplicities \(j_1,j_2\), color \(c\) occurs if \(c\le j_1\) or \(c>\delta-j_2\). Since \(j_1+j_2\ge\delta\), every color occurs. Kernels are closed under taking multiples. Keeping any factor tested in full fixed, we conclude that each color covers \(U\times V\).

Extract one nonempty zero sum from each color. Add the unused indices to one block and lift the partition by Lemmas~\ref{lem:elim} and~\ref{lem:part}. This gives \(C(P)\ge\delta\), as required.
\end{proof}

The reversal of ranks matters even for simplex groups. Use the vertex case with \(U=\F_3^2,\ V=\F_2^2,\ W=0\), where \(\F_p\) is the field with \(p\) elements. Let \(u_1,\ldots,u_4\) be the forms \(x,y,x+y,x-y\) on \(U\) divided by three in \(\T\), and \(v_1,v_2,v_3\) the forms \(z,t,z+t\) on \(V\) divided by two. Take the fifteen characters
\[
 \pm u_i\quad(2\le i\le4),\qquad
 v_j,\ v_j+u_1,\ v_j-u_1\quad(1\le j\le3).
\]
They separate points and sum to zero. By Section~\ref{sec:sgrp} they define a simplex whose degree is the largest sum of the representatives in \([0,1)\). The three \(v_j\) take values \(0,1/2\) and the other entries form opposite pairs. The sum is half the number of nonzero entries. At a test point, exactly three entries vanish by \figref{cover}. Setting either component to zero can only add zeros, by coprimality. Thus \(s=6\) and \(\delta=15-12=3\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\foreach \k/\dx in {0/0,1/7.68}{
 \begin{scope}[xshift=\dx cm,x=1.27cm,y=.66cm]
 \foreach \j in {1,2,3}{\node at (\j,4.9) {\(L_\j\)};}
 \foreach \i in {1,2,3,4}{\node[left=2pt] at (.5,5-\i) {\(K_\i\)};}
 \foreach \j in {1,2,3}{\draw[ink!36,densely dotted] (\j,.58)--(\j,4.5);}
 \foreach \i in {1,2,3,4}{\draw[ink!36,densely dotted] (.50,\i)--(3.5,\i);}
 \ifnum\k=0
  \foreach \i in {1,2,3}{
    \draw[sea,semithick] (.63,\i-.34) rectangle (3.37,\i+.34);
    \foreach \j in {1,2,3}{\node[fill=white,inner sep=1pt] at (\j,\i) {\(1,2\)};}}
  \node at (2,-.22) {(a) \(\phantom{-}u_i,\,-u_i\quad(i=2,3,4)\)};
 \else
  \foreach \j in {1,2,3}{
    \draw[ink,dashed,semithick] (\j-.48,.56) rectangle (\j+.48,4.46);
    \draw[sea,semithick] (\j-.412,3.65) rectangle (\j+.412,4.35);
    \node[fill=white,inner sep=1pt] at (\j,4) {\(3,2,1\)};
    \foreach \i in {1,2,3}{\node[fill=white,inner sep=1pt] at (\j,\i) {\(3\)};}}
  \node at (2,-.22) {(b) \(v_j,\ v_j+u_1,\ v_j-u_1\)};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{Two laminar families. Set \(K_i=\ker u_i\setminus\{0\}\) and \(L_j=\ker v_j\setminus\{0\}\). Each cell \(K_i\times L_j\) represents two test points in \(\F_3^2\times\F_2^2\). In (a), \(\pm u_i\) give colors \(1,2\) to each lower row. In (b), \(v_j\) gives color \(3\) to column \(j\), and \(v_j\pm u_1\) give colors \(2,1\) to its top cell. All \(24\) points receive all three colors.}
\label{fig:cover}
\end{figure}

If both families started with color one, the lower three rows would miss color three. With the indicated order, each color contains a zero sum among the last nine characters, one term for each \(j\). The whole color need not sum to zero. For instance, the remaining terms of color one sum to \(u_2+u_3+u_4\ne0\).

\Needspace{14\baselineskip}
Let \(\widetilde P\) denote \(P\) in the affine lattice \(v_1+\Gamma_P\). Any lattice point of \(P\) can serve as origin, and all choices of origin and basis are equivalent under affine unimodular maps. A gap in the coefficients \(h_i^*(P)=[t^i]h_P^*(t)\) can force a decomposition in this lattice.
\Needspace{6\baselineskip}
\begin{samepage}
\begin{corollary}\label{cor:gap}
If \(h^*_{i+1}(P)=0\) for an integer \(i\ge0\), then \(C(\widetilde P)\ge d+1-2i\). In particular \(\widetilde P\) has width one when \(d>2i\).
\end{corollary}
\end{samepage}
\begin{proof}
The vanishing criterion of Hofscheier, Katth\"an and Nill \cite[Corollary~3.2]{HKN} gives \(\deg\widetilde P\le i\). Since \(\widetilde P\) is spanning in its lattice, Theorem~\ref{th:cyc} gives the stated length, at least two if \(d>2i\).
\end{proof}
For \(i\ge1\) this lowers the quadratic threshold in \cite[Corollary~3.7]{HKN} to \(2i\). The simplex \(2\Delta_{2i}\) and its lattice pyramids attain the length bound. For \(i=0\), \(h_1^*(P)=0\) makes \(P\) an empty simplex, unimodular in its generated lattice. Section~\ref{sec:ex} illustrates the role of the lattice.

\section{Reduction to a simplex}\label{sec:red}
After eliminating the circles we have \(\ell\) characters for \(n=d+1\) vertices. We will restore \(n-\ell\) coordinates without increasing the degree, so that every Cayley decomposition still lifts to \(P\).

\subsection{The group of a simplex}\label{sec:sgrp}
Values on the vertices of a simplex determine an affine function. A single finite group decides whether this function is integral and gives the Ehrhart degree.

Let \(A_S\) have columns \((v_i,1)\) for the ordered vertices \(v_1,\ldots,v_n\) of \(S\). In this basis the ambient lattice is \(\widetilde{\Lambda}_S=A_S^{-1}\Z^n\), with coordinate sum as height. Following Batyrev and Hofscheier \cite{BH} and Higashitani \cite{Hig}, put
\[
 \Lambda_S=\{x\in\T^n:A_Sx=0\text{ in }\T^n\}
           =\widetilde{\Lambda}_S/\Z^n .
\]
We write the group additively. Its coordinate characters \(\chi_i(x)=x_i\) sum to zero.

Conversely, take a finite subgroup of \(\T^n\) on which the coordinate sum vanishes. Its inverse image in \(\R^n\) is a lattice with primitive height function, since every unit vector has height one. In the induced lattice at height one, \(\conv(e_1,\ldots,e_n)\) realizes the subgroup. This determines the ordered simplex up to affine unimodular equivalence \cite[Theorem~2.3]{BH}.

For \(x\in\Lambda_S\) define its height by \(\htg(x)=\sum_i\fr{x_i}\) and its support by \(\supp x=\{i:x_i\ne0\}\). The lattice points of \(kS\) correspond to nonnegative vectors in \(\widetilde{\Lambda}_S\) of height \(k\). Splitting their coordinates into fractional and integer parts gives
\begin{equation}\label{eq:height}
 h_S^*(t)=\sum_{x\in \Lambda_S}t^{\htg(x)},\qquad
 \htg(x)+\htg(-x)=|\supp x|.
\end{equation}
The integer parts give the denominator \((1-t)^n\) in this parallelepiped formula \cite{BH,BR}. Each index in the support contributes one to the second sum. The degree is the largest height in \(\Lambda_S\).

By Lemma~\ref{lem:part} applied to the vertices, integer values \(u_i\) extend to an integral affine function exactly when \(\sum_i u_i x_i=0\) in \(\T\) for every \(x\in\Lambda_S\). Hence \(C(S)\) is the maximum length of a zero-sum partition of the coordinate characters. With a common denominator \(a\), each block must sum to zero modulo \(a\) in every word \((a\fr{x_1},\ldots,a\fr{x_n})\), the splitting condition of Kurylenko \cite{Ku}. Scaling the entries and \(a\) together preserves this test.

What changes when we include all lattice points? Multiplication by \(A_S\) identifies \(\Lambda_S\) with \(\Z^n/A_S\Z^n\simeq\Z^d/L_S\), by subtracting one vertex column from the others. Since \(L_S\subseteq\Gamma_S\), we have an exact sequence
\[
 0\longrightarrow \Gamma_S/L_S\longrightarrow \Lambda_S
 \longrightarrow F_S\longrightarrow 0.
\]
The kernel is generated by the classes of nonvertex lattice points relative to a fixed vertex. Their barycentric coordinates lie in \([0,1)\) and sum to one. Conversely every element of height one gives such a point. Hence \(\Lambda_S\simeq F_S\) for an empty simplex, and \(S\) is spanning precisely when the height-one elements generate \(\Lambda_S\) \cite[Proposition~2.15]{Ku}.

In \(2\Delta_2\) the midpoints in \figref{mid}(a) represent all nonzero classes modulo \(2\Z^2\), so \(F_S=0\). For an intermediate case take \(T=\conv(0,e_1,e_2,(1,2,4))\) in \figref{tetra}, a facet of the thin simplex in \cite[Example~3.17]{BKN}. Every lattice point has first coordinate zero or one, so it lies on \(OB\) or \(AD\). The midpoint \(M\) of \(AD\) is the only one besides the vertices. Thus \(L_T=\Z^2\times4\Z\) and \(\Gamma_T=\Z^2\times2\Z\). The unimodular map \((x,y,z)\mapsto(y-x,2y-z,1-x)\) gives the representative with parameters \(p=1,\ q=2\) in Blanco and Santos \cite{Bl5}.

\begin{figure}[!htbp]
\centering\small
\begin{minipage}[c]{.265\linewidth}
\centering
\begin{tikzpicture}[font=\small,scale=.672,line join=round,line cap=round]
 \coordinate (O) at (0,0); \coordinate (A) at (3,-.6);
 \coordinate (B) at (-1,1.8); \coordinate (D) at (2,4);
 \coordinate (M) at (2.5,1.7);
 \fill[ink!5] (O)--(B)--(D)--cycle;
 \fill[ink!10] (O)--(D)--(A)--cycle;
 \draw[edge] (O)--(A)--(D)--(B)--cycle;
 \draw[hiddenedge] (A)--(B);
 \draw[edge,preaction={draw=white,line width=2.2pt}] (O)--(D);
 \draw[fiber] (O)--(B) (A)--(D);
 \foreach \p/\q in {O/below left,A/below right,B/left,D/above} {
   \node[point] at (\p) {};
   \node[\q,inner sep=2.4pt] at (\p) {\(\p\)};}
 \draw[ink,fill=white,line width=.88pt] (M) circle(2.3pt) node[right=2.5pt,ink] {\(M\)};
\end{tikzpicture}
\end{minipage}\hspace{.02\linewidth}
\begin{minipage}[c]{.665\linewidth}
\centering
\(\begin{tikzcd}[row sep=2.7em,column sep=2em]
 0\arrow[r]&\Gamma_T/L_T\arrow[r,hook]\arrow[d,"\simeq"']&\Lambda_T\arrow[r,two heads]\arrow[d,"\simeq"']& F_T\arrow[r]\arrow[d,"\simeq"']&0\\
 0\arrow[r]&\Z/2\Z\arrow[r,"\times 2"']&\Z/4\Z\arrow[r,"\mathrm{mod}\,2"']&\Z/2\Z\arrow[r]&0
\end{tikzcd}\)
\end{minipage}
\caption{A nonsplit sequence for \(T\) with vertices \(O=0,\ A=e_1,\ B=e_2,\ D=(1,2,4)\). The heavy edges lie over \(x=0,1\). For a lattice representative \((x,y,z)\), the vertical maps give \(z/2\) modulo two, \(z\) modulo four and \(z\) modulo two. The midpoint \(M=(1,1,2)\) of \(AD\) represents \(2\) in \(\Z/4\Z\).}
\label{fig:tetra}
\end{figure}

In the order \(O,A,B,D\), the element \(\lambda=(2,3,2,1)/4\) has height two and gives \((3e_1+2e_2+(1,2,4))/4=(1,1,1)\). Its last entry \(1/4\) gives order four, so \(\lambda\) generates \(\Lambda_T\). Its double is \((0,1,0,1)/2\), the class of \(M\). Both lifts of the nonzero element of \(F_T\) have order four, so the sequence does not split.

\Needspace{9\baselineskip}
\subsection{Restoring the missing coordinates}\label{sec:restore}
Replacing a block by several vertices could let a projection separate them. We keep two coordinates together by adding an independent variable to one and subtracting it from the other. Choosing it of order two keeps the height within the bound in \eqref{eq:inv}.

\begin{proof}[Proof of the first assertion of Theorem~\ref{th:reduction}]
Apply Lemma~\ref{lem:elim} down to \(k=0\). Now \(\sum_i a_i=n-\ell\) by \eqref{eq:inv}. On \(F_P\times(\Z/2\Z)^{n-\ell}\) take independent binary coordinate characters \(\beta_{ij}\), \(1\le i\le\ell,\ 1\le j\le a_i\), with values zero and \(1/2\). Replace each \(\alpha_i\) by the list
\begin{equation}\label{eq:binary}
 \beta_{i1},\ldots,\beta_{ia_i},\qquad
 \alpha_i-\sum_{j=1}^{a_i}\beta_{ij}.
\end{equation}
For \(a_i=0\) this is just \(\alpha_i\). The new list has \(n\) terms and sum zero, so its joint image \(\Lambda_S\subset\T^n\) defines a \(d\)-simplex \(S\). The map onto \(\Lambda_S\) may have a kernel.

Varying \(\beta_{ij}\) changes just its own entry and the last one. A zero-sum block must contain both or neither. Thus every such partition keeps each list together. Replacing the lists by their sums gives a partition of the \(\alpha_i\), which lifts to \(P\) by Lemmas~\ref{lem:elim} and~\ref{lem:part}. In particular \(C(S)\le C(P)\).

One assignment works for every projection. Send each lattice point in block \(i\) to the last vertex of list \(i\), defining \(\rho:P\cap\Z^d\to\operatorname{vert}(S)\), where \(\operatorname{vert}\) denotes the vertex set. For every integral affine projection \(\pi_S\) onto \(\Delta_t\), the lifted partition gives an integral affine projection \(\pi_P\) onto \(\Delta_t\) with \(\pi_P=\pi_S\circ\rho\) on the lattice points (\figref{lift}(a)).

Fix \(y\in F_P\) and let \(B_i\) be the sum of the representatives of the binary entries in list \(i\). The list contributes \(B_i+\fr{\alpha_i(y)-B_i}\) to the height. This is the least number at least \(B_i\) congruent to \(\alpha_i(y)\) modulo one, hence is nondecreasing in \(B_i\). Taking all binary entries equal to \(1/2\) maximizes every contribution at once. Since then \(B_i=a_i/2\), \eqref{eq:height} and \eqref{eq:inv} give
\[
 2\deg(S)
=\max_{y\in F_P}\sum_i\bigl(a_i+2\fr{t_i(y)}\bigr)
=n+\max_{y\in F_P}\sum_i g(t_i(y))\le n-\delta=2s .
\]
\end{proof}

\begin{figure}[!htbp]
\centering\small
\begin{minipage}[c]{.45\linewidth}
\centering
\(\begin{tikzcd}[column sep=.55em,row sep=3.1em]
 P\cap\Z^d\arrow[rr,"\rho"]\arrow[dr,dashed,"\pi_P"']&&
 \operatorname{vert}(S)\arrow[dl,"\pi_S"]\\
 &\operatorname{vert}(\Delta_t)&
\end{tikzcd}\)
\par\medskip (a)
\end{minipage}
\begin{minipage}[c]{.5\linewidth}
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
 \draw[edge,fill=ink!5] (0,0) rectangle (1.81,1.81);
 \foreach \x in {0,1.81}{\foreach \y in {0,1.81}{\node[point] at (\x,\y) {};}}
 \draw[decorate,decoration={brace,amplitude=4pt}] (1.99,1.81)--(1.99,0);
 \draw[proj] (2.26,.905)--(3.58,.905) node[midway,above] {\(\rho\)};
 \draw[edge,fill=ink!5] (3.95,.905)--(5.76,1.81)--(5.76,0)--cycle;
 \node[point] at (3.95,.905) {};
 \node[above left=1.3pt] at (3.95,.905) {\(v_3\)};
 \foreach \p/\q in {1/0,2/1.81}{
  \node[point] at (5.76,\q) {};
  \node[right] at (5.76,\q) {\(v_\p\)};}
 \foreach \p in {(4.855,.4525),(4.855,1.3575),(5.76,.905)}{
  \draw[ink,fill=white,line width=.74pt] \p circle(1.96pt);}
\end{tikzpicture}
\par\medskip (b)
\end{minipage}
\caption{One assignment for all projections. In (a), \(\rho\) is a map of sets fixed before \(\pi_S\) is chosen. The dashed arrow is the restriction of an integral affine projection of \(P\). In (b), we omit both apices. The four corners of the square map to \(v_3\) of the doubled triangle. The open circles are lattice midpoints, forcing \(\pi_S(v_1)=\pi_S(v_2)=\pi_S(v_3)\). For \(t=1\) each apex forms its own block.}
\label{fig:lift}
\end{figure}

On merging the square in \figref{pyr} we obtain \(a=2\). Its list is \(\beta_1,\beta_2,-\beta_1-\beta_2\), with a separate zero character at the apex. The base gives zero and the permutations of \((1/2,1/2,0)\), so \(S\) is a lattice pyramid over \(2\Delta_2\). The midpoints in \figref{lift}(b) force \(C(S)=2\), whereas \(C(P)=3\). Thus the reduction can increase \(b\).

\Needspace{8\baselineskip}
\subsection{Attainment at a fixed degree}\label{sec:attain}
How many vertices can remain after we remove all lattice pyramid vertices? The answer bounds \(b\). We then show that reduction preserves degree whenever \(b\) is maximal.

A zero character gives a lattice pyramid vertex \cite{BH} and a singleton in a longest partition. To count the others we use the support argument of Nill \cite{Nill} and Higashitani \cite{Hig}.

For \(\deg(S)\le s\), choose \(x\in\Lambda_S\) of largest support \(I\), of size \(k\le2s\) by \eqref{eq:height}. For \(y\in\Lambda_S\) put \(J=\supp y\setminus I\) and \(u=|J|\). The entries of \(y\) and \(x+y\) differ on \(I\) and agree off \(I\). Counting nonzero entries gives
\[
 \begin{array}{c|cc}
   & (y_i,x_i+y_i) & \text{nonzero entries}\\ \hline
 i\in I & (a,b),\ a\ne b & \ge1\\
 i\in J & (a,a),\ a\ne0 & 2
 \end{array}
 \qquad
 \begin{aligned}
 k+2u&\le|\supp y|+|\supp(x+y)|\\
      &\le 2k .
 \end{aligned}
\]
Thus \(u\le\lfloor k/2\rfloor\). Project the group onto the coordinates outside \(I\). Its largest support has size at most \(\lfloor k/2\rfloor\), so iteration bounds the number of nonzero characters by
\[
 \sum_{j\ge0}\lfloor 2s/2^j\rfloor=4s-s_2(s)
\]
by summing over the binary digits of \(s\), with \(s_2(s)\) the number of ones. The nonzero characters, if any, form a block since their sum is zero. Hence \(b(S)\le4s-s_2(s)-1\) for \(s>0\), and \(b(S)=0\) for \(s=0\).

\begin{proof}[Completion of the proof of Theorem~\ref{th:reduction}]
By the first assertion these bounds hold for \(b(P)\). Every degree occurs, using \(\Delta_1\) for zero and \(2\Delta_{2s}\) for \(s>0\). Thus \(M(s)\) exists. Choose \(P\) attaining it and let \(u\le s\) be the degree of its associated simplex \(S\).

To raise the degree, take a \emph{free join}. For \(P_i\subset\R^{d_i}\) this is the convex hull of \((P_1,0,0)\) and \((0,P_2,1)\) in \(\R^{d_1+d_2+1}\) with the standard lattice. A point as one factor gives a lattice pyramid. At height \(k\) and last spatial coordinate \(z\), the two heights are \(k-z,z\). This unimodular change splits the homogenized lattice.

For simplices \(S_1,S_2\) the resulting group is \(\Lambda_{S_1}\times\Lambda_{S_2}\) on disjoint coordinates. Heights add, so degrees add. Each zero-sum block splits into zero sums by restriction to the two factors, discarding empty parts. Thus the length is at most the sum of the two lengths. Combining longest partitions attains this sum, so \(C\) and \(b\) are additive.

If \(u<s\), the free join of \(S\) with \(2\Delta_{2(s-u)}\) would have degree \(s\) and value \(b(S)+2(s-u)>M(s)\), since \(b(S)\ge b(P)=M(s)\). Thus \(u=s\), and \(S\) attains the maximum.
\end{proof}

How large a dimension is needed? For \(s\ge1\) delete all zero characters of a maximizing simplex. Each deletion preserves heights and lowers both \(n\) and \(C\) by one. We retain \(b\) in dimension at most \(4s-s_2(s)-1\). Adding pyramid vertices now gives
\begin{equation}\label{eq:fixed}
 \min_{\dim P=d,\,\deg(P)=s} C(P)=d+1-M(s)
 \qquad\bigl(d\ge4s-s_2(s)-1\bigr).
\end{equation}
The definition of \(M(s)\) gives the lower bound. For \(s\ge2\) the formula holds for empty simplices with \(M_{\rm e}(s)\), since neither operation introduces a height-one element.

\subsection{Thin simplices}\label{sec:thin}
When \(d\ge2s\), \eqref{eq:height} gives \(|\supp x|\le2s<n\). How much follows just from the existence of a zero coordinate for each \(x\in\Lambda_S\)? Omitting one factor in the product of Section~\ref{sec:width} will control both width and character orders.

For a simplex the local \(h^*\)-polynomial \(\ell^*_S(t)\) is the sum in \eqref{eq:height} restricted to elements of full support \cite{BKN}. These correspond to lattice points in the open parallelepiped \(\{A_Sx:x\in(0,1)^n\}\). A simplex is \emph{thin} if \(\ell^*_S=0\), that is, if the coordinate kernels cover \(\Lambda_S\)~\cite{Ku}.

Thin polytopes have bounded width in each dimension \cite{BKN}. For simplices of sufficiently large width in fixed dimension, Nill \cite{NillWidth} proves positivity of all local coefficients of indices \(1,\ldots,d\). Our uniform bound settles Conjectures~1.5 and~1.6 of Kurylenko \cite{Ku}.

\Needspace{8\baselineskip}
\begin{samepage}
\begin{theorem}\label{th:thin}
Every thin lattice simplex of positive dimension has width at most two. If its width exceeds one, then \(d\) is even and each vertex is the unique maximizer of some integral affine function of width two. In each fixed dimension there are only finitely many such exceptions to width one up to affine unimodular equivalence.
\end{theorem}
\end{samepage}
\begin{proof}
Suppose \(\latwidth(S)>1\) and write \(\chi_i\) for the coordinate characters on \(\Lambda_S\). No nonempty proper subset of the indices gives a zero sum, since it and its complement would give a projection onto the unit segment. In particular each \(\chi_i\) is nonzero. By thinness, \(\prod_i(1-\ee(\chi_i(x)))\) vanishes everywhere. Expanding and averaging leaves only the empty and full sets by character orthogonality, giving \(1+(-1)^n=0\). Thus \(d=n-1\) is even.

Fix \(i\) and set \(R_i(x)=\prod_{j\ne i}(1-\ee(\chi_j(x)))\). Only the empty set contributes to its average, so \(\E R_i=1\). Wherever \(R_i(x)\ne0\), thinness forces \(\chi_i(x)=0\). Thus multiplication by \(\ee(-m\chi_i)\) leaves \(R_i\) unchanged for every integer \(m\), as in Lettl and Sun \cite[p.~348]{LS}. Expanding gives
\[
1=\E_{x\in \Lambda_S}\bigl[\ee(-m\chi_i(x))R_i(x)\bigr]
  =\sum_{\substack{J\subseteq\{1,\ldots,n\}\setminus\{i\}\\
                  \sum_{j\in J}\chi_j=m\chi_i}}(-1)^{|J|}.
\]
The positive sum expresses every multiple of \(\chi_i\) as a sum of an even number of the other characters. Take \(m=-2\) and such a set \(J\), possibly empty if \(\ord(\chi_i)=2\). The sum over all other indices is \(-\chi_i\ne-2\chi_i\), so some index other than \(i\) lies outside \(J\). By \(2\chi_i+\sum_{j\in J}\chi_j=0\), the values two at \(i\), one on \(J\) and zero elsewhere define an integral affine function. It has width two and a unique maximum at vertex \(i\).

There are \(2^{d-1}\) even subsets of the other \(d\) indices, so \(\ord(\chi_i)\le2^{d-1}\). Each coordinate lies in the finite union of the subgroups of \(\T\) of orders at most \(2^{d-1}\). Hence only finitely many subgroups \(\Lambda_S\) occur, each determining the simplex with its ordered vertices.
\end{proof}

In particular, up to affine unimodular equivalence, only finitely many simplices of dimension \(2s\) and degree at most \(s\) have width two for each \(s\ge1\). For example, negating \(1-y\) in \figref{mid}(c) gives a unique maximum at \(B\).

Question~1.4 of Kurylenko \cite{Ku} concerns the spanning case. Borger, Kretschmer and Nill \cite{BKN} observe that a spanning polytope which is a join of two faces is their free join if every lattice point lies in one of them. For simplices, a width-one projection gives such faces. We give the argument in terms of heights.

\Needspace{7\baselineskip}
\begin{samepage}
\begin{corollary}\label{cor:spanningthin}
In each dimension there are only finitely many spanning thin lattice simplices that are not free joins, up to affine unimodular equivalence. There are none in odd dimension.
\end{corollary}
\end{samepage}
\begin{proof}
Dimension zero is immediate. If \(S\) has width one, its two vertex classes \(I,J\) are zero-sum blocks. Each \(x\in\Lambda_S\) therefore has nonnegative integral partial heights on \(I,J\). When \(\htg(x)=1\), one partial height vanishes and \(x\) is supported on the other class.

Since \(S\) is spanning, these elements generate \(\Lambda_S\) by Section~\ref{sec:sgrp}. Hence \(\Lambda_S\) and its inverse image in \(\R^n\) split along \(I,J\). Taking the unit vectors at height one gives a free join of the two faces \cite[Lemma~2.9]{Ku}. The remaining spanning thin simplices have width greater than one, so Theorem~\ref{th:thin} gives both conclusions.
\end{proof}

\Needspace{6\baselineskip}
The bound \(\ord(\chi_i)\le 2^{d-1}\) in the proof of Theorem~\ref{th:thin} is attained in every even dimension \(d\ge2\). Let \(a,b\) generate the two summands of \(H=\Z/2\Z\oplus\Z/2^{d-1}\Z\). On the dual group \(\widehat H\) of characters \(\phi\colon H\to\T\), each \(h\in H\) defines the evaluation \(\phi\mapsto\phi(h)\). Take as coordinates the evaluations at
\[
 a,\quad b,\quad a+2^j b\quad(0\le j\le d-2).
\]
The evaluations at \(a,b\) separate points of \(\widehat H\), so the image \(\Lambda_S\) is isomorphic to \(\widehat H\). The sum of the displayed elements is \(da+2^{d-1}b=0\). Since the positive coefficients of \(b\) sum to exactly \(2^{d-1}\), a nonempty proper subset summing to zero would have to consist of \(a\) alone or of its complement. Both sums equal \(a\ne0\), so \(\latwidth(S)>1\).

For \(d=4\), \figref{kernels} displays all sixteen characters. With columns ordered as \(5,1,2,4,3\), the generating rows are \((4,0,1,2,1)\) and \((4,4,0,4,4)\) modulo eight, the nonspanning case~6 in Kurylenko's Table~1.1 \cite{Ku}. Here \(-2b=(a+2b)+(a+4b)\), so the width-two function for \(b\) has vertex values \((0,2,0,1,1)\) in our original order.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=5.8mm,y=4.48mm,font=\small,inner sep=1pt]
 \foreach \u/\xoff/\title in {0/0/{(a) \(\phi(a)=0\)},1/11/{(b) \(\phi(a)=1/2\)}}{
   \begin{scope}[xshift={\xoff*5.8mm}]
     \node at (3.5,6.3) {\title};
     \node[anchor=east] at (-.72,5) {\(v\)};
     \draw[black!65,thin] (-.43,4.54)--(7.43,4.54);
     \foreach \r/\lab in {4/a,3/b,2/{a+b},1/{a+2b},0/{a+4b}}
      {\node[anchor=east] at (-.72,\r) {\(\lab\)};}
     \foreach \v in {0,...,7}{
        \node at (\v,5) {\(\v\)};
        \foreach \r/\alpha/\beta in {4/1/0,3/0/1,2/1/1,1/1/2,0/1/4}{
          \pgfmathtruncatemacro{\tst}{mod(4*\u*\alpha+\v*\beta,8)}
          \ifnum\tst=0 \fill (\v,\r) circle[radius=1.95pt];
          \else \draw[ink!38,line width=.45pt] (\v-.065,\r)--(\v+.065,\r);
          \fi
        }}
   \end{scope}}
\end{tikzpicture}\par
\caption{A cover by five kernels for \(d=4\). Each column is a character \(\phi\) with \(\phi(b)=v/8\). A dot in row \(h\) means \(\phi(h)=0\). In (a), every column has a dot in row \(a\). In (b), each column belongs to exactly one kernel. Across the two arrays the two dots in row \(b\) give the index \(16/2=8\).}
\label{fig:kernels}
\end{figure}

In general, if \(\phi(a)\) and \(\phi(b)\) are both nonzero, then \(\phi(a)=1/2\) and \(\phi(b)\) has order \(2^{j+1}\) for some \(0\le j\le d-2\). Thus \(2^j\phi(b)=1/2\), giving \(\phi(a+2^jb)=0\). Hence \(S\) is thin and has width two. Evaluation at \(b\) has order \(2^{d-1}\). By the determinant of the homogenized vertices, the normalized volume \(d!\operatorname{vol}(S)\) equals \([\widetilde{\Lambda}_S:\Z^n]=|\Lambda_S|=2^d\).

There is a more general reason for the bound on the orders. Let \(H_1,\ldots,H_k\) be subgroups of a finite abelian group \(G\), possibly repeated, with at least one proper subgroup. Choose \(x\in G\) belonging to as few as possible, say \(\nu<k\) of them. For \(J=\{i:x\in H_i\}\) and \(H=\bigcap_{i\in J}H_i\) (with \(H=G\) for \(\nu=0\)), we have
\begin{equation}\label{eq:subgroups}
 [G:H]\le 2^{k-\nu-1}.
\end{equation}
For \(\nu>0\), Lettl and Sun \cite[Theorem~1.3]{LS} allow arbitrary cosets and give \(2^{k-\nu}\) and an arithmetic bound. Their product argument for subgroups gains a factor of two if we keep the signs. For related character products and parity criteria see Szegedy \cite{Sze}.

For each \(j\notin J\) choose a character \(\psi_j\) vanishing on \(H_j\) and nonzero at \(x\), using a cyclic factor of \(G/H_j\). Then \(f=\prod_{j\notin J}(1-\ee(\psi_j))\) is nonzero at \(x\) and vanishes off \(H\). Indeed, a point missing a subgroup in \(J\) must lie in some \(H_j\) with \(j\notin J\) to reach multiplicity \(\nu\).

Multiplication by \(\ee(\psi)\) for any character \(\psi\) trivial on \(H\) fixes \(f\) and adds \(\psi\) to each character in its expansion. By uniqueness of the expansion, a nonzero coefficient repeats with the same sign on a coset of the character group of \(G/H\). Each of these \([G:H]\) characters needs a distinct subset of the \(k-\nu\) factors. These subsets must all be chosen with the same parity, even for a positive coefficient and odd for a negative one. Since \(k-\nu>0\), either parity allows just \(2^{k-\nu-1}\) subsets, proving \eqref{eq:subgroups}.

For a thin simplex of width two, the kernels \(\ker\chi_i\) cover \(\Lambda_S\). Since \(R_i\) has mean one, some point belongs only to \(\ker\chi_i\). Thus \(k=d+1,\ \nu=1\) and \eqref{eq:subgroups} gives \(\ord(\chi_i)=[\Lambda_S:\ker\chi_i]\le2^{d-1}\). The cover is irredundant and its full intersection is trivial. Theorem~1.11 in the manuscript of Nagy, Pach and Tomon \cite{NPT} therefore gives \(|\Lambda_S|\le\exp(O(d\log\log d))\) as \(d\to\infty\).

\section{Examples separating the bounds}\label{sec:ex}
We separate the roles of the lattice, the quotient and the codegree. The same construction from codes then gives counterexamples to Higashitani's proposed bound on \(b\).

Why change lattices in Corollary~\ref{cor:gap}? Take the six-dimensional simplex \(S\) with \(\Lambda_S\) generated by \((1,3,4,13,19,20,27)/29\). Of the first fourteen positive multiples, the fourth, sixth, seventh and thirteenth have height four and the others have height three. Opposite heights are complementary to seven, so \(h_S^*(t)=1+14t^3+14t^4\). The subset sums of the first three numerators are \(0,1,3,4,5,7,8\). Among subsets of the last four, only the empty and full sets give negatives of these residues modulo \(29\), namely \(0\) and \(-8\). Thus \(C(S)=1\) despite \(h_2^*(S)=0\). Since there is no element of height one, the simplex is empty. In its generated lattice it is unimodular and all seven vertices can be separated.

\subsection{Two lengths for the same group}\label{sec:codes}
Can the same quotient give both equality and failure in \(b(S)\le2s\)? We use binary codes. The Hamming weight \(\operatorname{wt}(c)\) counts the nonzero entries of a word \(c\).

Let \(V\subset\F_2^N\) be a linear subspace with all weights even. Dividing the bits by two gives a group as in Section~\ref{sec:sgrp}. By \eqref{eq:height} its simplex has dimension \(N-1\) and degree half the maximum weight. The rows of a generator matrix form a basis of \(V\). A block sums to zero on every word exactly when its columns sum to zero over \(\F_2\).

Height one corresponds to weight two. Thus the simplex is empty exactly when weight two is absent. More generally, empty simplices occur in every nonnegative degree except one, which requires a height-one element. The standard simplex has degree zero. For \(s\ge2\), the all-ones word of length \(2s\) generates a code giving an empty simplex of degree \(s\).

The seven nonzero columns in \(\F_2^3\) generate the binary simplex code, as in Higashitani's \(\Delta(3)\) \cite{Hig}. Each nonzero linear form is one on four columns, so \(d=6,\ s=2,\ r=5\). The columns are the points of the Fano plane. Its lines are the triples \(x,y,x+y\) for distinct points \(x,y\). In \figref{matrix}(a), the line \(123\) and its complement both sum to zero. A block needs at least three columns, so \(C(S)=2\) and \(b(S)=5>2s\). Emptiness gives \(F_S\simeq\Lambda_S\simeq(\Z/2\Z)^3\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\begin{scope}[scale=.95]
 \coordinate (p1) at (-2,0); \coordinate (p2) at (2,0);
 \coordinate (p4) at (0,{2*sqrt(3)}); \coordinate (p3) at (0,0);
 \coordinate (p5) at (-1,{sqrt(3)}); \coordinate (p6) at (1,{sqrt(3)});
 \coordinate (p7) at (0,{2/sqrt(3)});
 \draw[edge] (p1)--(p4)--(p2) (p1)--(p6) (p2)--(p5) (p3)--(p4);
 \draw[edge] (p7) circle[radius=1.15470054cm];
 \draw[fiber] (p1)--(p2);
 \foreach \i/\pos in {1/below,2/below,3/below,4/above,5/left,6/right}{
   \node[point] at (p\i) {}; \node[\pos=1.3pt] at (p\i) {\(\i\)};}
 \node[point] at (p7) {};
 \node[above right,inner sep=1pt,xshift=3.7pt,yshift=7pt] at (p7) {\(7\)};
\end{scope}
\node at (0,-.96) {(a)};
\begin{scope}[shift={(3.86,.76)},x=.787cm,y=.545cm]
 \foreach \r/\bits in {2/{1,0,1,0,1,0,1,0,0},1/{0,1,1,0,0,1,1,0,0},0/{0,0,0,1,1,1,1,1,1}}{
  \foreach \b [count=\i] in \bits{\node at (\i,\r) {\(\b\)};}}
 \draw[ink,semithick] (3.50,-.47)--(3.50,2.47);
 \draw[ink,dashed] (7.50,-.47)--(7.50,2.47);
 \draw[ink,line width=.8pt] (.83,2.54)--(.54,2.54)--(.54,-.54)--(.83,-.54)
  (9.17,2.54)--(9.46,2.54)--(9.46,-.54)--(9.17,-.54);
 \foreach \i in {1,...,7}{\node at (\i,3.30) {\(\i\)};}
 \foreach \i in {8,9}{\node at (\i,3.30) {\(e_3\)};}
 \foreach \i in {1,2,3}{\node at (\i,-1.27) {\(+1\)};}
 \foreach \i in {4,5,6,7}{\node at (\i,-1.27) {\(-1\)};}
 \node[anchor=east] at (.5,-1.27) {\((-1)^{c_i}\)};
 \draw[sea,line width=1.1pt] (.70,2.77)--(3.3,2.77);
\end{scope}
\node at (7.72,-.96) {(b)};
\end{tikzpicture}
\caption{In (a), each line of the Fano plane, including the circle, is a triple with sum zero. In (b), the first seven columns give the line \(123\) and its complement. Two more copies of column \(4\) form a third block. The signs below the original matrix illustrate Section~\ref{sec:mom}. For its last row \(c\), deleting \(123\) lowers the sum of the signs from \(-1\) to \(-4\).}
\label{fig:matrix}
\end{figure}

Append two copies of \(e_3\) as in \figref{matrix}(b). The nonzero weights are four and six, so the simplex stays empty and \(s=3\). The new columns form a third block. Only \(e_3\) repeats and it occurs three times, so at most one block has size two. Four blocks would need at least \(2+3+3+3=11\) columns. Thus \(C(S)=3\) and \(b(S)=9-3=2s\) with the same quotient.

\subsection{Integral and rational codegrees}\label{sec:codeg}
The hypothesis \(d>2s\) in Theorem~\ref{th:width} amounts to \(r>(n+1)/2\). How does this compare with criteria from adjunction theory? For a primitive integral linear form \(u\), the lattice distance from \(x\in P\) to the supporting hyperplane on the minimum side is \(u(x)-\min_P u\). Maximize the least facet distance over \(x\in P\). Its reciprocal is the \(\mathbb Q\)-codegree \(\mu\) \cite{DR}. Using all nonzero integral forms gives the Fine \(\mathbb Q\)-codegree \(\mu^F\) \cite{GH}. Adding constraints can only decrease the maximum. An interior lattice point of \(rP\) divided by \(r\) allows displacement \(1/r\) for every form. Thus \(\mu\le\mu^F\le r\).

In Conjecture~3 of \cite{DR}, Di Rocco, Haase, Nill and Paffenholz ask for a Cayley sum when \(\mu>n/2\). For a common ambient space of the factors, the proposed bound reads \(b(P)\le\lfloor2(n-\mu)\rfloor\). Their Theorem~3.4 uses
\[
 D(x)=2(d-\lfloor x\rfloor)+
 \begin{cases}1&\text{if \(x\) is integral},\\0&\text{otherwise}.\end{cases}
\]
Except for a unimodular simplex, \(d>D(\mu)\) gives \(b(P)\le D(\mu)\). Their Corollary~3.7 gives width one for \(\mu>n/2\) in odd dimension and \(\mu\ge(d+2)/2\) in even dimension. Garz\'on and Haase \cite[Theorem~4.3]{GH} give the same dimension test with \(\mu^F\). Kang's preprint \cite{Kang} states the common ambient bound for \(\mu>n/2\).

On a simplex the barycentric coordinate \(\lambda_i\) at vertex \(i\) becomes integral on the lattice when multiplied by \(\ord(\chi_i)\), the least possible positive multiplier. This integral form is primitive since it vanishes at another vertex, so a common divisor of the linear coefficients would divide the constant term too. It measures distance from the opposite facet. Equalizing the distances gives \(\mu=\sum_i1/\ord(\chi_i)\) \cite{DR}. For the first seven columns of \figref{matrix}(b), \(\mu=7/2=n/2\). Corollary~3.10 of \cite{DR} already gives width one here, since an empty simplex is inequivalent to \(2\Delta_d\).

To fall strictly below \(n/2\) for \emph{both} rational codegrees, take the columns of the matrix
\[
 \left(\begin{array}{rrr|rrr|rr|rr}
  1&1&1&1&1&1&0&0&0&0\\
  0&1&-1&0&1&-1&1&-1&1&-1
 \end{array}\right)
 \qquad\text{over }\F_3 .
\]
Evaluate \((a,b)\) on the columns and divide the residues \(0,1,2\) by three. For \(b\ne0\) each triple gives all three residues and each pair gives \(1,2\), for height four. For \(b=0\) the heights are \(0,2,4\) as \(a=0,1,2\). Thus \(h_S^*(t)=1+t^2+7t^4\). This empty simplex has \(d=9,\ s=4,\ r=6\). The triples and pairs give four blocks. A block meeting the first six columns needs at least three of them. Each other block needs at least two columns, so \(C(S)=4\).

Let \(z\) be the sum of the six barycentric coordinates in the two triples. With \(z\) fixed, denote the best displacement by \(\sigma(z)\) for the facets and by \(\sigma^F(z)\) for all integral forms. We obtain the two graphs in \figref{profiles} from
\[
 \sigma(z)=\min\{z/2,3(1-z)/4\},\qquad
 \sigma^F(z)=\min\{z/2,(1-z)/2\}.
\]
Indeed, the ten facet distances are \(3\lambda_i\). Averaging within each group of vertices gives the first upper bound. For the second, the two triple indicators sum to \(z\) and the two pair indicators to \(1-z\). Each indicator is integral affine.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,x=9.62cm,y=11.2cm]
\draw[ink!64,densely dotted] (0,.25)--(.5,.25)--(.5,0) (0,.3)--(.6,.3)--(.6,0);
\draw[proj] (-.04,0)--(1.065,0) node[right] {\(z\)};
\draw[proj] (0,-.017)--(0,.375);
\draw[ink,line width=1.03pt] (0,0)--(.6,.3)--(1,0);
\draw[sea,line width=1.22pt,dash pattern=on 4pt off 2pt] (.5,.25)--(1,0);
\fill[sea] (.5,.25) circle (2.42pt);
\fill[ink] (.6,.3) circle(2.42pt);
\foreach \i/\v in {0/0,.5/{\frac12},.6/{\frac35},1/1}{
\node[below=2pt] at (\i,0) {\(\v\)};}
\foreach \i/\v in {.25/{\frac14},.30/{\frac3{10}}}{
\node[left=2pt] at (0,\i) {\(\v\)};}
\node[above left=1pt] at (.31,.155) {\(z/2\)};
\node[above right=2pt] at (.76,.18) {\(3(1-z)/4\)};
\node[below left=2pt] at (.79,.101) {\((1-z)/2\)};
\node[above right=1.75pt] at (.60,.30) {\(\sigma\)};
\node[above left=2.25pt,fill=white,inner sep=1.65pt] at (.50,.25) {\(\sigma^F\)};
\end{tikzpicture}
\caption{Largest inward displacement at fixed total barycentric weight \(z\) on the first six vertices. The two graphs agree up to \(z=1/2\). Using all integral forms gives the dashed continuation and maximum \(1/4\). Using only facet normals gives the solid continuation and maximum \(3/10\). The reciprocals are the two rational codegrees.}
\label{fig:profiles}
\end{figure}

Assign barycentric weights \(z/6\) to the first six vertices and \((1-z)/4\) to the others. These attain the facet bound. For the Fine bound take the vertex values of a nonconstant integral affine function of minimum zero. Testing their relation on \((1,0)\in\F_3^2\) shows that the first six values sum to a multiple of three. A positive sum contributes at least \(3z/6=z/2\). If it is zero the last four values sum to at least two, since no column vanishes. They contribute at least \((1-z)/2\). Taking reciprocals of the maxima gives
\[
 \mu=10/3 < \mu^F=4 < n/2=5 < r=6 .
\]

Could we take lattice pyramids and restrict the projection to the base? Each step preserves \(b\) and adds one to \(\mu\). The Fine codegree of a lattice pyramid over \(P\) is \(\max\{2,1+\mu^F(P)\}\) \cite[Theorem~3.12]{GMH}. After \(j\) steps, \(d=9+j,\ \mu=10/3+j,\ \mu^F=4+j\). Thus \(D(\mu)=12\) and \(D(\mu^F)=11\), so the tests first apply at \(j=4,3\), respectively.

Kang's hypothesis holds from \(j=4\) and gives \(b\le13\), or \(12\) with the refinement in Section~6 of \cite{Kang}. Even if we could replace \(\mu\) by \(\mu^F\) there, we would get \(11\). Restriction may lose all \(j\) factors from the apices, as when the base maps to a single vertex. To guarantee two factors on the base from the length alone we need \(10+j-b\ge j+2\), or \(b\le8\).

\subsection{Counterexamples from binary codes}\label{sec:bch}
For an even binary code of length \(N\) with maximum weight \(2s\), the associated simplex satisfies
\[
 4s-b(S)=(4s-N)+C(S).
\]
We want the maximum weight close to \(N/2\) and no short nonempty zero sums among the columns. The duals of primitive binary Bose--Chaudhuri--Hocquenghem (BCH) codes meet both requirements. They give explicit counterexamples to Higashitani's conjecture and a comparison for Section~\ref{sec:random}.

For an integer \(m\ge2\), put \(q=2^m\) and \(N=q-1\). Let \(\F_q\) be the field of \(q\) elements, with multiplicative group \(\F_q^\times\). Take an integer \(u\ge1\) with \(2u-2<\sqrt q\). The primitive narrow-sense binary BCH code of designed distance \(2u+1\) consists of the binary vectors \(z=(z_x)_{x\in\F_q^\times}\) satisfying
\[
 \sum_{x\in\F_q^\times}z_x x^i=0,\qquad 1\le i\le 2u.
\]
For a generator \(\gamma\) of \(\F_q^\times\), the polynomial \(\sum_{j=0}^{N-1}z_{\gamma^j}X^j\) thus vanishes at \(\gamma,\ldots,\gamma^{2u}\). We have \(2u<N\), since \(u=1\) for \(q=4\) and \(\sqrt q+2<q-1\) for \(q\ge8\). Geometric summation gives the all-ones word. A nonzero word has weight at least \(2u+1\), since any \(a\le2u\) columns in the first \(a\) equations give an invertible Vandermonde matrix after scaling.

The dual code, the orthogonal complement over \(\F_2\), therefore has even weights. A set of columns of its generator matrix sums to zero precisely when its indicator belongs to the original code. Each block uses at least \(2u+1\) columns.

To bound the dual weights let \(\Tr(y)=\sum_{i=0}^{m-1}y^{2^i}\) be the trace to \(\F_2\). It is a nonzero linear form since its polynomial has degree \(q/2<q\). Multiplication by a nonzero scalar permutes the field, so \(y\mapsto\Tr(ay)\) gives all \(q\) binary linear forms as \(a\) varies. Even exponents give squares of earlier equations. Thus the dual words are
\[
 \bigl(\Tr(f(x))\bigr)_{x\in\F_q^\times},
 \qquad f(X)=\sum_{i=1}^{u}a_iX^{2i-1},\quad a_i\in\F_q .
\]
Indeed, the dual is the row space of the equations written over \(\F_2\), and the coefficients \(a_i\) account for every binary linear combination of these rows.

A nonzero \(f\) has odd degree, prime to the characteristic. Since \(y\mapsto(-1)^{\Tr(y)}\) is a nontrivial additive character, the Weil bound in Carlet's manuscript \cite[Theorem~11]{Car} gives
\[
 \left|\sum_{x\in\F_q}(-1)^{\Tr(f(x))}\right|
 \le(\deg f-1)\sqrt q .
\]
Since \(f(0)=0\), the sum equals \(q-2\operatorname{wt}(c)\) for the corresponding dual word of length \(q-1\). This gives the Carlitz--Uchiyama bound \(|\operatorname{wt}(c)-q/2|\le(u-1)\sqrt q\) for \(f\ne0\) in the form used by F\'erard \cite{Fer}.

For \(u=2\) every \(m\ge8\) gives a counterexample. Indeed the nonzero weights are at least \(q/2-\sqrt q>2\), so the simplex is empty. The bounds \(s\le q/4+\sqrt q/2\) and \(C(S)\le(q-1)/5\) give
\[
 b(S)-\frac{17s-4}{6}\ge\frac{11q-170\sqrt q-16}{120}>0 .
\]
The numerator is positive at \(\sqrt q=16\) and increases thereafter. Since \(d\ge b(S)\), the strict dimension hypothesis holds as well. For instance \(m=10\) gives \(s\le272\) and \(b(S)\ge819\), whereas the proposed bound is at most \(770\).

Can we use a smaller field? For \(m=7\) this estimate allows weight \(74\). The actual maximum is \(72\), and this difference of one in the degree suffices. The distributions for both parities are classical. See Schoof \cite[\S4]{Schoof} for the two tables and Kasami \cite{Kas} for earlier work. We give a direct calculation for \(m=7,8\).

Write \(f(X)=aX+bX^3\) and \(W(a,b)=\sum_{x\in\F_q}(-1)^{\Tr(f(x))}\), so the weight is \((q-W(a,b))/2\). For \(b=0\) the sum is zero unless \(a=0\), when it is \(q\). For \(b\ne0\) use \(x,x+y\) as the variables in \(W(a,b)^2\). Since \(\Tr(byx^2)=\Tr((by)^{q/2}x)\), the sum over \(x\) vanishes unless \(by^2+(by)^{q/2}=0\). Squaring this coefficient gives \(by(by^3+1)\). For each nonzero root \(by^3=1\), so \(f(y)=ay+1\). Hence
\[
 W(a,b)^2=q\left(1+\sum_{y^3=b^{-1}}(-1)^{\Tr(ay+1)}\right).
\]

For \(q=256,\ a=0,\ b=1\), there are three cube roots of unity and \(\Tr(1)=0\) since \(m=8\) is even. Thus \(W^2=1024\) and the weight is \(112\) or \(144\). Each nonzero cube has three cube roots, so the weight is divisible by three. Since \(112\equiv1\pmod3\), it is \(144\), attaining the upper bound. Hence \(s=72\). The \(51\) cosets of the subgroup of order five give \(51\) blocks. Multiplication by a generator permutes each coset and scales each of its first four power sums by a factor different from one. Thus \(C(S)=51\) and \(b(S)=204\), one above the proposed bound.

For \(q=128\) each \(b\ne0\) gives a single root, since cubing permutes the group of order \(127\). Exactly half the \(a\)'s give zero and the other half give \(W=\pm16\). Summing over \(a\) leaves only the term \(x=0\) by orthogonality, so \(\sum_a W(a,b)=128\). Thus \(36\) values of \(a\) give \(16\) and \(28\) give \(-16\), corresponding to weights \(56\) and \(72\). Only the zero pair represents the zero word, and hence the parametrization is injective. For the associated simplex \(S\), counting the words of each height gives
\[
 h_S^*(t)=1+4572t^{28}+8255t^{32}+3556t^{36}.
\]

Here \(8255=127+127\cdot64\) includes the \(127\) nonzero linear words. The simplex is empty with \(d=126,\ s=36\) and length at most \(\lfloor127/5\rfloor=25\). Since \(126>(17\cdot36-4)/6=101+1/3\), Higashitani's conjecture would require at least \(127-101=26\) factors.

To attain \(25\) factors we seek \(24\) disjoint blocks of five. Their complement will be a block of seven. Choose a root \(z\) of \(X^7+X+1\) in an algebraic closure of \(\F_2\). Repeated squaring of \(z^8=z^2+z\) gives \(z^{128}=z\), so \(z\in\F_{128}\). Since \(z\ne0,1\) and \(127\) is prime, it generates \(\F_{128}^\times\). Index the columns by the exponents of \(z\) modulo \(127\). Take
\[
 \begin{array}{ll}
 B_1=\{3,5,14,37,88\}, & B_2=\{13,29,60,62,114\},\\
 B_3=\{27,53,55,63,94\}, & B_4=\{1,25,36,50,72\}.
 \end{array}
\]
Reducing each power by \(z^7=z+1\), for instance \(z^{14}=z^2+1\), gives \(\sum_{i\in B}z^i=\sum_{i\in B}z^{3i}=0\) for each of these sets \(B\). For \(B_1\), in the order displayed, the first three listed powers of \(z\) and the last two have the same sum, \(1+z^2+z^3+z^5\). For the cubes of these terms both sums equal \(1+z+z^4+z^6\). These two tests suffice, since the equations with exponents two and four follow by squaring. Raising both sums to the fourth power gives another block \(4B=\{4i\bmod127\mid i\in B\}\).

Multiplication by \(4\) has order seven modulo \(127\). Since \(4^4\equiv2\pmod{127}\), its orbits are the binary cyclotomic cosets. The \emph{coset leader} is the least exponent, found by rotating the seven binary digits and taking the minimum. The fifteen entries of \(B_1,B_2,B_3\) have distinct leaders (\tabref{orbits}). Thus \(4^jB_i\), \(1\le i\le3,\ 0\le j<7\), give \(21\) disjoint blocks. In the orbit of \(9\), for example, \(72,36\) go to \(34,17\) and then \(9,68\), leaving \(18\). The table gives three more blocks and their complement in the unused orbits, so \(C(S)=25\) and \(b(S)=102\).

\begin{table}[!htbp]
\centering\small
\caption{Orbits of multiplication by \(4\) modulo \(127\). On the left the coset leaders are in the order of the entries of \(B_1,B_2,B_3\). On the right each row partitions a remaining orbit \(O\). Read down the columns after \(\min O\) to obtain three blocks of five and the complement \(R\) of seven.}
\label{tab:orbits}
\setlength{\tabcolsep}{4.45pt}
\begin{tabular}[t]{@{}lrrrrr@{}}
\toprule
\multicolumn{6}{c}{Coset leaders}\\
\midrule
 \(B_1\)&3&5&7&21&11\\
 \(B_2\)&13&29&15&31&23\\
 \(B_3\)&27&43&55&63&47\\
\bottomrule
\end{tabular}
\hspace{6.3mm}
\begin{tabular}[t]{@{}crrrr@{}}
\toprule
 \(\min O\)&\(B_4\)&\(4B_4\)&\(16B_4\)&\(R\)\\
\midrule
 \(1\)&\(1\)&\(4\)&\(16\)&\(64,2,8,32\)\\
 \(9\)&\(72,36\)&\(34,17\)&\(9,68\)&\(18\)\\
 \(19\)&\(50,25\)&\(73,100\)&\(38,19\)&\(76\)\\
 \(0\)&\(\varnothing\)&\(\varnothing\)&\(\varnothing\)&\(0\)\\
\bottomrule
\end{tabular}
\end{table}

Taking \(u=\lfloor N^{1/4}\rfloor\) for large \(m\) gives an empty simplex of degree \(s_m=N/4+O(N^{3/4})\) with \(C(S)=O(N^{3/4})\). Hence \(4s_m-b(S)=O(N^{3/4})\). To see that this estimate holds at every sufficiently large degree \(s\), start with \(t=s\). While \(t\) exceeds a fixed large constant, choose \(m\) with \(t/4<2^{m-2}\le t/2\) and subtract \(s_m\) from \(t\). Since \(t/5\le s_m\le3t/5\), the successive remainders decrease geometrically and the last one is at least two. Realize this last degree \(t\) by the binary repetition code generated by the all-ones word of length \(2t\). In the direct sum of these codes every nonzero word still has weight at least four, so the free join is empty. Both the degree and \(b\) are additive. For the resulting simplex \(S\), summing the losses over the geometrically decreasing remainders gives \(4s-b(S)=O(s^{3/4})\). Section~\ref{sec:random} reduces this loss to \(O(s^{2/3}(\log s)^{1/3})\).

\Needspace{10\baselineskip}
\section{Disjoint relations among characters of order two}\label{sec:mom}
The examples in Section~\ref{sec:bch} have many columns and few disjoint zero sums. How few can there be? For the lower bound on \(4s-M(s)\), we use the degree to find a short zero sum even after removing many columns.

\subsection{From supports to binary signs}
For a large integer \(s\), take a simplex \(S\) of degree \(s\) attaining \(M(s)\) by Theorem~\ref{th:reduction}. Write \(G=\Lambda_S\). Discard the zero characters, each of which adds one to both \(n\) and \(C(S)\). Among the others, let \(N\) have order two and \(R\) have larger order. Let \(p_*\) be the largest number of disjoint nonempty zero sums among these \(N+R\) characters. Any unused terms together sum to zero, so a maximum family covers the list. Hence
\[
 4s-M(s)=h+p_*,\qquad h=4s-N-R .
\]
A small \(h\) must therefore force many disjoint relations. We will see that almost all characters then have order two. As long as \(m\ge\varepsilon N\) of these remain, with \(\varepsilon>0\) fixed, we will find a relation of size \(O_\varepsilon(H^2/m)\), where \(H=\max(h,\varepsilon N^{2/3})\). Removing it decreases \(m^2\) by \(O_\varepsilon(H^2)\). We can therefore extract at least a constant times \(N^2/H^2\) relations. Balancing \(H\) against \(N^2/H^2\) explains the exponent \(2/3\).

Indeed, a character of order \(q\) is nonzero on a fraction \(1-1/q\) of \(G\). Averaging \(|\supp x|\le2s\) from \eqref{eq:height} gives \(N/2+2R/3\le2s\), hence \(h\ge R/3\). If \(h>2(4s)^{2/3}\), then \(4s-M(s)\ge h\) already gives the desired bound. We may therefore assume \(h\le2(4s)^{2/3}\), so \(R\le3h\) and \(N=4s-O(s^{2/3})\).

For the characters \(\chi_1,\ldots,\chi_N\) of order two put \(X_i=\ee(\chi_i)\in\{1,-1\}\). On the coset of \(x\) modulo their common kernel, the signs are constant and the corresponding coordinates contribute \(\sum_{i=1}^N(1-X_i(x))/2\) to the support. The quotient embeds in \((\Z/2\Z)^N\), so a character of order greater than two is nontrivial on the kernel. It is therefore nonzero on at least half of each coset. Averaging the support on the coset of \(x\) gives
\begin{equation}\label{eq:S0}
 \frac{N-S_N(x)}2+\frac R2\le2s,\qquad
 S_N(x)=\sum_{i=1}^N X_i(x)\ge-h \qquad(x\in G).
\end{equation}

A \emph{relation} is a nonempty set of indices whose signs have product identically one, or equivalently whose characters sum to zero. The words \(\bigl((1-X_i(x))/2\bigr)_{i=1}^N\), \(x\in G\), form a binary linear code \(V\). A set is a relation precisely when its indicator is a nonzero word in \(V^\perp\). Plagne and Schmid \cite{PS} use this correspondence to study disjoint zero sums. For the weighted version over prime fields see Marchan, Ordaz, Santos and Schmid \cite{MOSS}.

For comparison, consider just the first relation. The \emph{covering radius} is the maximum distance of a binary word from \(V\), counting positions where words differ. By \eqref{eq:S0} every weight in \(V\) is at most \((N+h)/2\), so the all-ones word has distance at least \((N-h)/2\) from \(V\). Boyvalenkov, \"Ozbudak and Stoyanova \cite{BOS} use this word for dual BCH codes. Since \(h<N\) for large \(s\), \(V^\perp\ne0\). Its minimum nonzero weight, the \emph{dual distance}, is the size of a shortest relation.

Suppose there is no relation of size at most \(2j+2\), where \(j\to\infty\) and \(j=o(N)\). Then the dual distance is at least \(2j+3\). With \(u=j+1\), Tiet\"av\"ainen's bound \cite[(3.9)]{Tie2} gives a covering radius of at most
\[
 \frac{N-1}{2}-(\sqrt u-u^{1/6})\sqrt{N-1-u}
 =\frac N2-(1-o(1))\sqrt{Nj}.
\]
Here any \(k=2j+2\) signs are independent, since each nonempty product of at most \(k\) signs has mean zero. This gives the same bound by Bazzi \cite[Corollary~1.3]{Bazzi}. Comparing with the distance of the all-ones word yields \(h\ge(2-o(1))\sqrt{Nj}\).

The difficulty is to repeat the argument. After deleting \(N-m\) signs the direct lower bound drops to \(-h-(N-m)\). For the first seven columns of \figref{matrix}(b), \(h=4\cdot2-7=1\). The signs \((+,+,+,-,-,-,-)\) in the last row sum to \(-h\). Deleting the line \(123\) leaves four negative signs. To retain the bound \(-h\), we will average the \emph{original} sum under a measure chosen using only the remaining signs. The proof below is independent of the covering radius estimates.

\subsection{A change of measure}
Reorder the \(N\) signs so \(X_1,\ldots,X_m\) remain, and put \(S_m=\sum_{i=1}^m X_i\). For a real function \(Q\) of these signs with \(\E Q^2=1\) under the uniform measure on \(G\), give \(x\in G\) probability \(Q(x)^2/|G|\). By \eqref{eq:S0},
\[
 -h\le\E(S_NQ^2)=\E(S_m Q^2)+\sum_\psi \E(\psi Q^2),
\]
where the sum runs over the removed signs, with multiplicity. If there is no short relation left, we will make \(\E(S_mQ^2)\) so negative that the right side falls below \(-h\). We need only an upper bound on each \(\E(\psi Q^2)\).

For \(I\subseteq\{1,\ldots,m\}\), put \(X_I=\prod_{i\in I}X_i\), with \(X_\varnothing=1\). Multiplying by \(X_r\) adds or cancels a factor, changing the size of the index set by one. We group the products by size and alternate signs between consecutive sizes. For integers \(1\le L\le j<m/2\) and \(0\le v\le j+1\), put
\[
 p_v=\binom mv^{-1/2}\sum_{|I|=v}X_I,\qquad
 Q=\frac1{\sqrt L}\sum_{v=j-L+1}^j(-1)^v p_v,\qquad
 \theta=\frac{j}{m-j+1}.
\]
For \(z\) negative signs, grouping products by the number of negative factors gives \(\sum_{|I|=v}X_I=K_v^{(m)}(z)\), the binary Krawtchouk polynomial \cite{BOS}. Our normalization makes the \(p_v\) orthonormal under the next hypothesis. Only adjacent levels then contribute to \(\E(S_m Q^2)\).

\Needspace{12\baselineskip}
\begin{samepage}
\begin{lemma}\label{lem:mom}
Suppose there is no relation of size at most \(2j+2\) in the remaining list. Then \(\E Q^2=1\) and
\begin{align}
 \E(S_m Q^2)&=-\frac2L\sum_{v=j-L+1}^{j-1}\sqrt{(v+1)(m-v)},\label{eq:mainmom}\\
 \E(\psi Q^2)&\le 2\theta+\frac{2\theta}{1-\theta}\label{eq:psi}
\end{align}
for every nontrivial homomorphism \(\psi:G\to\{1,-1\}\), with multiplication in the image. Equivalently, \(\psi=\ee(\chi)\) for a character \(\chi\) of order two.
\end{lemma}
\end{samepage}
\begin{proof}
For distinct \(I,J\) of sizes at most \(j+1\), the symmetric difference \(I\triangle J\) has size between \(1\) and \(2j+2\). Thus \(X_I X_J=X_{I\triangle J}\) is a nontrivial character and has mean zero. The products at these levels are orthonormal, so \(p_0,\ldots,p_{j+1}\) are orthonormal and \(\E Q^2=1\).

In \(S_m\sum_{|I|=v}X_I\), each set of size \(v+1\) arises in \(v+1\) ways, according to the index added. Each set of size \(v-1\) arises in \(m-v+1\) ways, according to the index removed. Normalizing gives
\[
 S_m p_v=\sqrt{(v+1)(m-v)}\,p_{v+1}
      +\sqrt{v(m-v+1)}\,p_{v-1}
 \qquad(1\le v\le j).
\]
By orthogonality, \(\E(S_m p_vp_w)=0\) unless \(|v-w|=1\). Each adjacent pair in \(Q\) occurs in both orders with coefficient \(-1/L\), giving \eqref{eq:mainmom}. For \(m=31,\ j=5,\ L=4\), the three edges in \figref{moments}(a) give \(-(\sqrt{87}+\sqrt{112}+\sqrt{135})/2\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=13.96mm,y=6mm,font=\small,inner sep=1.65pt]
 \foreach \v/\coef in {1/0,2/+,3/-,4/+,5/-,6/0}{
   \coordinate (q\v) at (\v,0);
   \node at (\v,-.68) {\(p_{\v}\)};
   \node at (\v,1.68) {\(\coef\)};
 }
 \foreach \v/\w/\wt in {1/2/60,2/3/87,3/4/112,4/5/135,5/6/156}{
   \ifnum\v=1 \draw[dashed,ink!80] (q\v)--(q\w);
   \else \ifnum\v=5 \draw[dashed,ink!80] (q\v)--(q\w);
   \else \draw[line width=1.00pt,sea] (q\v)--(q\w);\fi\fi
   \node at (\v+.5,.65) {\(\sqrt{\wt}\)};}
 \foreach \v in {1,6}{\draw[fill=white] (q\v) circle[radius=2pt];}
 \foreach \v in {2,3,4,5}{\fill (q\v) circle[radius=2pt];}
 \node at (3.5,-2.04) {(a) Multiplication by \(S_m\)};
 \node at (8.12,.45) {%
   \(\renewcommand{\arraystretch}{1.1}\setlength{\arraycolsep}{4pt}
    \begin{array}{c|cccc}
      v\backslash w &2&3&4&5\\ \hline
      2&2\theta&0&\theta&0\\
      3&0&2\theta&0&\theta\\
      4&\theta&0&2\theta&0\\
      5&0&\theta&0&2\theta
    \end{array}\)};
 \node at (8.12,-2.04) {(b) Upper bounds for \(\psi\)};
\end{tikzpicture}\par
\caption{The two estimates in Lemma~\ref{lem:mom} with \(m=31\), \(j=5\), \(L=4\) and \(\theta=5/27\). In (a), signs above the vertices give the coefficients of \(2Q\). Each solid edge contributes minus half its weight to \(\mathbb E(S_mQ^2)\). In (b), each entry bounds \((-1)^{v+w}\mathbb E(\psi p_vp_w)\) from above. Zeros bound nonpositive terms. Dividing the sum by \(4\) gives \(\mathbb E(\psi Q^2)\le3\theta\).}
\label{fig:moments}
\end{figure}

For \eqref{eq:psi}, fix a nontrivial \(\psi\) as in the lemma. The average of \(\psi X_I X_J\) is one if \(X_I X_J=\psi\) and zero otherwise. Hence \(\sqrt{\binom mv\binom mw}\,\E(\psi p_vp_w)\) counts the ordered pairs \(I,J\) of sizes \(v,w\) with this product. Given \(I\), at most one \(J\) of size \(w\le j\) works by orthogonality. Since \(\binom mr/\binom m{r+1}=(r+1)/(m-r)\le\theta\) for \(0\le r<j\), we obtain for \(v<w\le j\)
\[
 0\le\E(\psi p_vp_w)\le
 \sqrt{\binom mv\big/\binom mw}\le\theta^{(w-v)/2}.
\]
Terms with \(w-v\) odd in \(\E(\psi Q^2)\) have coefficient \(-1/L\). Dropping them gives the zeros in \figref{moments}(b).

The diagonal \(v=w\) needs a better count. Group the pairs by their intersection \(K=I\cap J\) and symmetric difference \(D=I\triangle J\). Since \(|I|=|J|\), the set \(D\) has even size \(2a\). Also \(a\ge1\) since \(X_D=\psi\ne1\). Every pair in this class has the form
\[
  (K\cup A,\ K\cup(D\setminus A)),\qquad A\subseteq D,\quad |A|=a .
\]
Taking \(|A|=a-1\) gives pairs of sizes \(v-1,v+1\) with the same product \(X_K^2 X_D=\psi\), since \(X_K^2=1\) (\figref{transfer}). Each \(a\)-subset contains \(a\) such subsets and each of these lies in \(a+1\) of the larger ones. Counting incidences gives
\[
 \binom{2a}{a}\bigg/\binom{2a}{a-1}=\frac{a+1}{a}\le2 .
\]
The pairs determine \(K,D\), so the classes are disjoint. Each set of size \(v-1\) has at most one partner of size \(v+1\), since two would give a relation of size at most \(2v+2\le2j+2\). Summing over classes bounds the diagonal count by \(2\binom m{v-1}\). Normalizing gives
\[
 \E(\psi p_v^2)\le 2\binom m{v-1}\big/\binom mv
    =\frac{2v}{m-v+1}\le2\theta .
\]
The \(L\) diagonal terms therefore contribute at most \(2\theta\) in total. For \(b\ge1\) there are \(\max(0,L-2b)\) pairs of levels with \(w-v=2b\) and as many in reverse order. After division by \(L\) they contribute at most \(2\theta^b\). Summing the geometric series gives \eqref{eq:psi}.
\end{proof}
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,inner sep=1.5pt,line cap=round]
 \coordinate (v2) at (0,0);
 \coordinate (v3) at (4.54,0);
 \coordinate (v4) at (2.27,2.97);
 \coordinate (v5) at (2.27,1.08);
 \draw[line width=.67pt,ink] (v2)--(v4)--(v3) (v2)--(v5)--(v3) (v5)--(v4);
 \draw[line width=1.47pt,sea] (v2)--(v3);
 \foreach \i/\j/\pos in {2/3/below,2/4/left,3/4/right,2/5/above,3/5/above,4/5/right}
   {\path (v\i)--node[midway,\pos=3pt] {\(\i\j\)}(v\j);}
 \foreach \v/\pos in {2/left,3/right,4/above,5/below}
    {\fill (v\v) circle[radius=2.1pt] node[\pos=3.5pt] {\(\v\)};}
 \node at (9.30,1.48) {\(\renewcommand{\arraystretch}{1.38}\setlength{\arraycolsep}{5pt}
    \begin{array}{c@{\quad}cc}
     A&I=K\cup A&J=K\cup(D\setminus A)\\ \hline
     \{2,3\}&\{1,2,3\}&\{1,4,5\}\\
     \{2\}&\{1,2\}&\{1,3,4,5\}\\
     \{3\}&\{1,3\}&\{1,2,4,5\}
    \end{array}\)};
\end{tikzpicture}\par
\caption{Fix \(K=\{1\}\) and \(D=\{2,3,4,5\}\). The six edges represent two-element subsets \(A\) of \(D\), and the vertices represent singletons. The array gives \((I,J)\) for edge \(23\) and its two ends. All have \(X_IX_J=X_D\). Counting incidences gives \(6\cdot2=4\cdot3\).}
\label{fig:transfer}
\end{figure}

\Needspace{8\baselineskip}
\subsection{Extracting the relations}
How short a relation can we still find? If \(L\to\infty,\ L=o(j)\) and \(j=o(m)\), each of the \(L-1\) summands of \eqref{eq:mainmom} is \((1+o(1))\sqrt{mj}\). Under the hypothesis of Lemma~\ref{lem:mom}, \(\E(S_m Q^2)=-(2+o(1))\sqrt{mj}\). To make this fall below \(-H\) for \(H\ge h\), choose \(j\) just above \(H^2/(4m)\). The largest sublists then give the shortest bounds.

Fix \(0<\varepsilon<1/4\) and put \(H=\max(h,\varepsilon N^{2/3})\). The second term ensures that \(j\) grows even if \(h\) stays bounded. At each stage with \(\varepsilon N\le m\le N\) take
\[
 j=\left\lceil\frac{(1+\varepsilon)H^2}{4m}\right\rceil,
 \qquad L=\lfloor\sqrt j\rfloor .
\]
Since \(\varepsilon N^{2/3}\le H\le2(4s)^{2/3}\) and \(N/(4s)\to1\), we have \(j=\Theta_\varepsilon(N^{1/3})\) uniformly over these stages. Thus \(1\le L\le j<m/2\) for large \(N\), with \(L\to\infty\), \(L/j\to0\) and \(\theta=O_\varepsilon(N^{-2/3})\).

Suppose that at some such stage there is no relation of size at most \(2j+2\) among the remaining signs. Lemma~\ref{lem:mom} then applies, and every removed sign is a nontrivial character. By \eqref{eq:psi}, their total contribution is bounded above by \(O(N\theta)=O_\varepsilon(N^{1/3})=o(H)\), even if some signs coincide. Since \(2\sqrt{mj}\ge\sqrt{1+\varepsilon}\,H\), the two estimates give
\[
 -h\le \E(S_NQ^2)
 \le -(2-o(1))\sqrt{mj}+O_\varepsilon(N^{1/3})
 \le -\bigl(\sqrt{1+\varepsilon}-o(1)\bigr)H .
\]
This contradicts \(H\ge h\) for large \(N\). Hence every sublist of the stated size contains a relation of size at most \(2j+2\).

Starting with all \(N\) signs, remove one such relation at a time until \(m<\varepsilon N\). The length \(\ell\) removed at a step satisfies \(\ell\le2j+2<(1+\varepsilon)H^2/(2m)+4\). To cancel the denominator \(m\) in the first term, count the decrease in \(m^2\). Each step decreases it by \(2m\ell-\ell^2\le(1+\varepsilon)H^2+8N\), and the total decrease exceeds \((1-\varepsilon^2)N^2\). Thus the number \(\tau\) of disjoint relations removed satisfies
\[
 \tau\ge\frac{(1-\varepsilon^2)N^2}{(1+\varepsilon)H^2+8N}
   =(1-\varepsilon-o(1))\frac{N^2}{H^2},
\]
since \(N/H^2\le\varepsilon^{-2}N^{-1/3}\). Each relation gives a zero-sum block, so \(p_*\ge \tau\). Using \(h\ge H-\varepsilon N^{2/3}\), we get
\[
 4s-M(s)\ge h+\tau\ge H-\varepsilon N^{2/3}
       +(1-\varepsilon-o(1))\frac{N^2}{H^2}.
\]
For \(B>0\), the minimum of \(H+B/H^2\) over \(H>0\) is \(3B^{1/3}/2^{2/3}\), attained at \(H=(2B)^{1/3}\). Apply this with \(B=(1-\varepsilon-o(1))N^2\) and divide by \((4s)^{2/3}\). Since \(N/(4s)\to1\), taking the lower limit as \(s\to\infty\) and then letting \(\varepsilon\downarrow0\) proves the first inequality of \eqref{eq:bounds}.

\section{Empty simplices near the upper bound}\label{sec:random}
To construct an empty simplex of degree exactly \(s\), we first choose a random binary matrix with \(N\) columns and even row weights. We will adjust the degree by a free join.

For the associated simplex \(S\) we want both terms in \(4s-b(S)=(4s-N)+C(S)\) small. To ensure \(C(S)\le N/(m+1)\) we exclude relations of size at most \(m\). Our union bound calls for \(k\) rows, with \(k\) of order \(m\log(N/m)\). To control the weights of their \(2^k\) combinations we allow an excess \(u\) of order \(\sqrt{Nk}\) above \(N/2\). Since the degree is half the maximum weight, a margin \(4s-N\ge2u\) suffices for degree at most \(s\). Balancing \(\sqrt{Nm\log(N/m)}\) against \(N/m\) suggests \(m\) of order \((N/\log N)^{1/3}\).

Put \(D=4s\), \(T=D^{2/3}(\log D)^{1/3}\), and fix \(c,\eta>0\). We choose a slightly larger margin to keep the degree at most \(s-2\). With \(\mathrm e=\exp(1)\) take
\[
 \begin{aligned}
 a&=2(1+\eta)\sqrt{c/3}, & N&=\lfloor D-aT\rfloor,\\
 m&=\left\lfloor c(D/\log D)^{1/3}\right\rfloor,
 & k&=\left\lceil\frac{(1+\eta)m\log(\mathrm e N/m)}{\log 2}\right\rceil .
 \end{aligned}
\]
Sample \(k\) rows independently and uniformly from the even-weight subspace of \(\F_2^N\). Its orthogonal complement consists of zero and the all-ones word. Thus for every fixed nonempty proper set of columns, the sum in each row is a fair bit. Since \(m<N\) for large \(s\), the probability of a relation of size at most \(m\) is at most
\[
 2^{-k}\sum_{i=1}^m\binom Ni
 \le 2^{-k}(\mathrm e N/m)^m\le(\mathrm e N/m)^{-\eta m}=o(1).
\]
Indeed, multiplying the sum by \((m/N)^m\le(m/N)^i\) for \(i\le m\) bounds the product by \((1+m/N)^N\le\mathrm e^m\). This controls the number of blocks. We now control the degree.

For each fixed nonzero coefficient vector in \(\F_2^k\) the row combination is uniform on the even-weight subspace, as we may fix all but one participating row. Put \(u=\sqrt{(1+\eta/2)Nk\log 2\,/2}=o(N)\), since \(k=o(N)\). For \(N\) independent fair bits, Hoeffding's inequality \cite{Hoeffding} bounds the probability of a weight outside \([N/2-u,N/2+u]\) by \(2\exp(-2u^2/N)\). Even parity has probability \(1/2\), so conditioning on it costs at most a factor of two. Summing over the \(2^k-1\) nonzero coefficient vectors gives a failure probability of at most
\[
 4\cdot2^k\exp(-2u^2/N)=4\cdot2^{-\eta k/2}=o(1).
\]
For every sufficiently large integer \(s\) some matrix satisfies both conditions. Every combination with nonzero coefficient vector has weight at least \(N/2-u>2\). Hence the rows are independent and their span contains no word of weight two. By Section~\ref{sec:codes} the simplex \(S\) is empty, with \(C(S)\le N/(m+1)\) and degree \(s'\le(N+2u)/4\). Substituting \(N/D\to1\) and \(\log(\mathrm e N/m)=(2/3+o(1))\log D\) gives
\[
 2u=\left(2\sqrt{(1+\eta/2)(1+\eta)c/3}+o(1)\right)T .
\]
For \(\eta>0\) this coefficient is strictly less than \(a\), so \(t=s-s'\ge(D-N-2u)/4\ge2\) for large \(s\).

Write \(G\) for the resulting generator matrix. Append the repetition code on \(2t\) coordinates by taking the direct sum
\[
 \begin{pmatrix}
  G & \mathbf 0\\
  \mathbf 0 & \underbrace{1\quad1\quad\cdots\quad1}_{2t}
 \end{pmatrix}.
\]
Since \(t\ge2\), the new row has weight at least four and the simplex stays empty. Pairing the \(2t\) identical columns gives the maximum \(t\) blocks. The free join has degree \(s'+t=s\) and value \(b(S)+t\). Thus
\[
 4s-M_{\rm e}(s)\le D-b(S)-t\le D-N+\frac{N}{m+1}\le(a+1/c+o(1))T .
\]
Divide by \(D^{2/3}(\log s)^{1/3}\) and take the upper limit as \(s\to\infty\). Since \(\log D/\log s\to1\), the resulting bound is \(a+1/c\). Letting \(\eta\downarrow0\) gives \(2\sqrt{c/3}+1/c\), whose minimum is \(3^{2/3}\) at \(c=3^{1/3}\). This proves Theorem~\ref{th:asym}.

Can we use fewer rows if short relations overlap? Let \(S\) be the simplex of the row space of a binary \(k\times N\) matrix with even row weights. The rows may be dependent. Write \(C=C(S)\). For integers \(a,t\ge1\),
\[
 a(t+2C)\le N\quad\Longrightarrow\quad
 2^k\ge\binom{N-2aC}{a}\ge t^a .
\]
Remove a maximal family of disjoint relations of size at most \(2a\). There are at most \(C\) of them, since the unused columns sum to zero. At least \(N-2aC\) columns remain. Distinct \(a\)-subsets of their positions give distinct sums. Otherwise their symmetric difference gives a relation of size at most \(2a\), as in Plagne and Schmid \cite[\S4.3]{PS}. For the last inequality choose one position in each of \(a\) disjoint groups of size \(t\).

If \(C=O(N^{2/3})\), take \(t=\lceil N^{2/3}\rceil\) and \(a=\lfloor N/(t+2C)\rfloor\). Then \(a\) has order \(N^{1/3}\) and \(k\log 2\ge a\log t\). Thus we need at least a constant times \(N^{1/3}\log N\) rows, even with overlaps.

\section{Conclusions and open questions}\label{sec:conclusion}
The two projections in \figref{projection} distinguish the first split from the longest decomposition. At degree \(s\ge1\) two factors are guaranteed from dimension \(2s+1\) on. In dimension \(2s\) even spanning polytopes with more than \(d+1\) vertices can have width two for \(s\ge2\).

Reduction to a simplex can cost a factor (\figref{lift}(b)). At a maximizer of \(b\) it preserves degree and length. Thus the linear bound for simplices improves the quadratic bound of Haase, Nill and Payne for all polytopes. In sufficiently large dimensions the minimum length at degree \(s\) is \(d+1-M(s)\), with \(M(s)=4s-s^{2/3+o(1)}\). Empty simplices already force the leading coefficient.

Is \(4s-M(s)\) of order \(s^{2/3}\)? If \(C(S)=O(N^{2/3})\), the row bound in Section~\ref{sec:random} forces the margin \(u\) in our union bound to be at least a constant times \(N^{2/3}\sqrt{\log N}\). For every sufficiently large \(N\), is there an even binary code of length \(N\) with \(C(S)=O(N^{2/3})\), maximum weight at most \(N/2+O(N^{2/3})\) and no word of weight two? Choosing \(N\) below \(4s\) by a sufficiently large multiple of \(s^{2/3}\) would then allow the same degree correction by a free join.

Does \(b(P)\le2s\) hold whenever \(F_P\) has at most two generators? The Fano plane in \figref{matrix}(a) rules out three in general. Even with two generators, the cross number argument can fail at two primes. The coloring in Section~\ref{sec:cyc} also has a limitation. On \((\Z/9\Z)^2\times(\Z/25\Z)^2\) with coordinates \(x,y,z,t\), dots mark membership in the kernels \(A,B\) of \(y/9+t/5,\ y/3+t/25\) modulo one, respectively.
\[
 \begin{array}{r|ccc}
       &(1,0,1,0)&(1,0,1,5)&(1,3,1,0)\\ \hline
 A=\{y=0,\ 5t=0\} &\bullet&\bullet&\\
 B=\{3y=0,\ t=0\} &\bullet&&\bullet
 \end{array}
\]
Both kernels have proper fibers in the second factor. They intersect on the test set and neither contains the other. Can we extract zero sums without laminarity?

\Needspace{4\baselineskip}
Can thin lattice polytopes have arbitrarily large width? Borger, Kretschmer and Nill~\cite[Question~3.19]{BKN} ask this also for spanning polytopes. Selyanin \cite[Question~6.20]{Sel} asks which widths occur. For thin simplices the kernel cover forces width at most two. Only finitely many classes in each dimension have width two, none in odd dimension. In the spanning case, width one forces a free join, answering Kurylenko's Question~1.4.

Beyond simplices, the Lawrence twists of Kurylenko and Nill \cite{KuN} give infinitely many spanning thin polytopes with \(d<2s\) in each dimension \(d\ge5\). They have width one by construction. So do thin Gorenstein polytopes of positive dimension \cite{BKN}. Unbounded width would require non-Gorenstein polytopes with \(d<2s\) and more than \(d+1\) vertices.

\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\end{document}